\documentclass[11pt]{amsart}

\usepackage[a4paper,margin=1in,heightrounded]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb}
\usepackage{mathtools}
\usepackage[expansion=false]{microtype}
\usepackage{tikz}
\usepackage{xcolor}
\usepackage[bookmarksnumbered,pdfdisplaydoctitle]{hyperref}

\definecolor{linkblue}{RGB}{35,72,139}
\hypersetup{
  colorlinks=true,
  linkcolor=linkblue,
  citecolor=linkblue,
  urlcolor=linkblue,
  pdftitle={Concentration of rational points, Hypothesis K, and the weak Manin conjecture},
  pdfauthor={Kevin Barreto and Liam Price},
  pdfsubject={Hypothesis K of Hardy and Littlewood for exponents k with k+1 prime, and bounds for integral and rational points from the truncated Vojta inequality}
}

\numberwithin{equation}{section}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\A}{\mathbb A}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\PP}{\mathbb P}
\newcommand{\dPP}{\check{\mathbb P}}
\newcommand{\OO}{\mathcal O}
\newcommand{\OOF}{\mathcal O_F}
\newcommand{\mcZ}{\mathcal Z}
\newcommand{\mcY}{\mathcal Y}
\newcommand{\mcE}{\mathcal E}
\newcommand{\mcW}{\mathcal W}
\newcommand{\mcC}{\mathcal C}
\newcommand{\mcU}{\mathcal U}
\newcommand{\eps}{\varepsilon}
\newcommand{\xx}{\mathbf x}
\newcommand{\Kbar}{\overline K}
\newcommand{\frp}{\mathfrak p}
\newcommand{\fib}[1]{\mcY^{[#1]}}
\newcommand{\norm}[1]{\lVert #1\rVert_\infty}
\newcommand{\qsim}{\sim_{\Q}}
\newcommand{\alog}{a_{\log}^+}
\newcommand{\sm}{\mathrm{sm}}
\newcommand{\Norm}{\mathrm N}
\DeclareMathOperator{\Supp}{Supp}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\Gal}{Gal}

\begin{document}

\title[Concentration, Hypothesis $K$, and weak Manin]{Concentration of rational points,\\ Hypothesis $K$, and the weak Manin conjecture}

\author{Kevin Barreto}
\address{Queens' College, University of Cambridge, Cambridge, CB3 9ET, United Kingdom}
\email{kb799@cam.ac.uk}

\author{Liam Price}
\email{liam.price2002@gmail.com}

\date{15 December 2026}



\begin{abstract}
Hardy and Littlewood's Hypothesis~$K$ asserts that a positive integer $n$ has $O_{k,\eps}(n^{\eps})$ representations as a sum of $k$ positive $k$-th powers. Assuming the truncated Vojta inequality of a recent OpenAI preprint, we establish their hypothesis for exponents $k\ge4$ such that $k+1$ is prime. More generally, under this assumption, a level set of an integral polynomial of degree $d\ge1$ in $s$ variables contains $O_{s,d,\eps}(B^{\eps})$ integral points $x$ with $\norm{x}\le B$, provided that the leading form of the polynomial has no nontrivial zero modulo some prime. Both bounds follow from a concentration theorem for points of bounded height in terms of the logarithmic Fujita invariant, and the projective form of this theorem yields the upper bound in the weak Manin conjecture over number fields. This work is entirely due to GPT-6.3 Astra.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

For $k\ge2$ and $n\ge1$, let
\[
 R_k(n)\coloneqq\#\{(x_1,\,\dots,\,x_k)\in\Z_{>0}^k:x_1^k+\dots+x_k^k=n\}.
\]
Hypothesis~$K$ of Hardy and Littlewood \cite{HL} is the assertion that $R_k(n)\ll_{k,\eps}n^{\eps}$~$\forall\eps>0$. For $k=2$, it holds, since Jacobi's two-square theorem gives $R_2(n)\le\tau(n)$, where $\tau(n)$ is the number of divisors of $n$. For $k=3$, it is false, as Mahler \cite{Ma} found infinitely many $n$ with $R_3(n)\gg n^{1/12}$. Erd\H{o}s \cite{Er} and, independently, Chowla showed moreover that, $\forall k\ge3$, $\exists c_k>0$ such that the number of representations of $n$ as a sum of $k$ $k$-th powers of nonnegative integers exceeds $\exp(c_k\log n/\log\log n)$ for infinitely many $n$. Fixing the positions of the zero summands and replacing them by ones, one obtains the same for $R_k$ with a smaller $c_k$. Thus, no power of $\log n$ can replace $n^{\eps}$. In the other direction, orthogonality and Hua's lemma \cite[Thm.~9]{Bou} give $R_k(n)\ll_{k,\eps}n^{1-\lfloor\log_2k\rfloor/k+\eps}$. In this work, we deduce Hypothesis~$K$ from the truncated Vojta inequality of \cite{OAI} whenever $k\ge4$ and $k+1$ is prime. We leave the remaining cases where $k+1$ is composite unresolved.

The mean-square form of the hypothesis, known as Hypothesis~$K^*$, is the bound
\begin{equation}\label{eq:weak}
 \sum_{n\le X}R_k(n)^2\ll_{k,\eps}X^{1+\eps}\qquad\forall\eps>0.
\end{equation}
It follows from Hypothesis~$K$, as $\sum_{n\le X}R_k(n)\le X$, but it tolerates large isolated values of $R_k$. Davidson and Wooley \cite[Thm.~1.2]{DW1} and Chow and Dietmann \cite[Cor.~1.5]{CD} have recently deduced \eqref{eq:weak} from the weak Bombieri--Lang conjecture over $\Q$, which the inequality of \cite{OAI} implies. This inequality enters our proofs only through the following special case.

\subsection*{The height inequality}
Let $F$ be a number field. We write $h$ and $H\coloneqq\exp h$ for logarithmic and multiplicative Weil heights relative to $F$, respectively, so that $H_\Q(x)=\max_i|x_i|$ if $x\in\PP^s(\Q)$ has coprime integral coordinates $x_0,\,\dots,\,x_s$. The height $h_L$ attached to a line bundle $L$ on a projective variety over $F$ is determined up to $O(1)$ \cite[Thm.~B.3.2]{HS}. We say that \eqref{eq:V} holds over $F$ if, for all smooth, projective and geometrically integral varieties $W$ over $F$, big line bundles $L$ on $W$ and $\eta\in\Q_{>0}$, $\exists Z\subsetneq W$ closed such that
\begin{equation*}\tag{V}\label{eq:V}
 h_{K_W}(w)\le\eta h_L(w)+O_{W,L,\eta}(1)\qquad\forall w\in W(F)\setminus Z.
\end{equation*}
This is Vojta's main conjecture \cite[Conj.~14.6(b)]{Voj} for rational points and empty boundary. Over every number field, it is a special case of \cite[Thm.~A]{OAI}. Indeed, for points of degree one and an empty boundary, the logarithmic discriminant in that theorem is constant and the truncated counting function vanishes, and its absolute heights become ours on multiplication by $[F:\Q]$. That theorem is accompanied by a formalisation in Lean, but, at the time of writing, the preprint has not been refereed. We therefore name \eqref{eq:V} as a hypothesis in each statement that depends on it. This is our only use of \cite{OAI}, and all other statements are unconditional. Only the case $\eta=1$ of \eqref{eq:V} enters the proofs of Theorems~\ref{thm:main}, \ref{thm:box} and~\ref{thm:aff}, and nothing effective is required of $Z$ or of the implied constant. If $W$ is of general type, one can take $L=K_W$ and $\eta<1$. Kodaira's lemma and Northcott's theorem then give the weak Bombieri--Lang conjecture over $F$, from which \eqref{eq:weak} follows.

\subsection*{Sums of like powers}
Our first result is the following.

\begin{theorem}\label{thm:main}
Assume \eqref{eq:V} over $\Q$. If $k\ge4$ and $k+1$ is prime, then $R_k(n)\ll_{k,\eps}n^{\eps}$~$\forall\eps>0$.
\end{theorem}

The first such exponents are $k=4,\,6,\,10,\,12,\,16,\,18,\,22,\,28$. For these, the theorem answers in the negative the question of \cite[Problem~322]{EP}, whether $R_k(n)>n^c$ for some $c>0$ and infinitely many $n$. Under the weak Bombieri--Lang conjecture over $\Q$, Davidson and Wooley \cite[Rem.~4.2]{DW1} obtain the bound $O_{k,\eps}(n^{\eps})$ for the number of representations by tuples outside a hypersurface that depends only on $k$ and $\eps$. For the exponents above, \eqref{eq:V} allows us to count all tuples. The theorem is a special case of a bound for level sets.

\begin{theorem}\label{thm:box}
Assume \eqref{eq:V} over $\Q$. Let $G\in\Z[x_1,\,\dots,\,x_s]$ have degree $d\ge1$ and leading form $G_d$, and suppose that, for some prime $p$, the only zero of $G_d$ in $\F_p^s$ is the origin. Then,
\[
 \#\{x\in\Z^s:\norm{x}\le B,\ G(x)=n\}\ll_{s,d,\eps}B^{\eps} \qquad\forall\eps>0,\ B\ge1,\ n\in\Z.
\]
\end{theorem}

By the Chevalley--Warning theorem, such a prime can exist only if $s\le d$, and $G_d$ is then anisotropic over $\Q_p$. If $k$ is odd, then $x_1^k+\dots+x_k^k$ vanishes at $(1,\,-1,\,0,\,\dots,\,0)$ and there is no such prime, as one expects from Mahler's result for $k=3$. In \S\ref{sec:local}, we show that the criterion behind Theorem~\ref{thm:box} applies to this form only if $k+1$ is prime (Proposition~\ref{prop:localexact}).

\begin{proof}[Proof of Theorem~\ref{thm:main}, assuming Theorem~\ref{thm:box}]
Let $p\coloneqq k+1$ and $G\coloneqq x_1^k+\dots+x_k^k$. By Fermat's little theorem, $G(x)$ is, for $x\in\F_p^k$, the number of nonzero coordinates of $x$ modulo $p$, and this number is at most $k<p$. Thus, Theorem~\ref{thm:box} applies with $s=d=k$, and we take $B=n^{1/k}$ and $k\eps$ in place of $\eps$.
\end{proof}

\subsection*{Concentration of rational points}
Theorem~\ref{thm:box} follows from a statement without local conditions. For a locally closed subset $U\subset\A^s_\Q$ and $P\ge1$, put
\[
 N_U(P)\coloneqq\#\{x\in U(\Q)\cap\Z^s:\norm{x}\le P\}.
\]
The degree of a closed subset of $\A^s$ is the sum of the degrees of the geometric irreducible components of its closure in $\PP^s$. Let $Y\subset\A^s$ be a geometrically integral closed subvariety of positive dimension over a field of characteristic zero, and $R\to\overline Y$ a projective resolution of singularities of its closure in $\PP^s$ such that the reduced inverse image $B$ of the hyperplane at infinity has simple normal crossings. With $H$ the pullback to $R$ of the hyperplane class, we put
\begin{equation}\label{eq:logdef}
 \alog(Y)\coloneqq\inf\{t\ge0:K_R+B+tH\text{ is pseudo-effective}\},
\end{equation}
and $\alog(Y)\coloneqq0$ if $Y$ is a point. This number, the \emph{threshold} of $Y$, does not depend on $R$ (Lemma~\ref{lem:threshold}). It is the positive part of the Fujita invariant of the pair $(R,B)$ with respect to $H$. If $Y$ is a curve, then $\alog(Y)>0$ if and only if $Y$ is the image of a nonconstant polynomial map $\A^1\to\A^s$, in which case we call $Y$ a \emph{polynomial curve}, and $\alog(Y)=1/\deg Y$ (Lemma~\ref{lem:curves}).

\begin{theorem}\label{thm:aff}
Assume \eqref{eq:V} over $\Q$, and let $s,D\ge1$ and $\eps>0$. Then, $\exists C=C(s,D,\eps)$ such that every closed subset $V\subset\A^s_\Q$ of degree at most $D$ contains geometrically integral closed subvarieties $Y_1,\,\dots,\,Y_m$ over $\Q$, with nonempty open subsets $U_i\subset(Y_i)_{\sm}$ over $\Q$, for which $m\le C$, $\deg Y_i\le C$, $\deg(Y_i\setminus U_i)\le C$, $V(\Q)=\bigcup_iU_i(\Q)$ and
\begin{equation}\label{eq:aff}
 N_{U_i}(P)\le CP^{\alog(Y_i)+\eps}\qquad\forall i\le m,\ P\ge2.
\end{equation}
\end{theorem}

The covering does not depend on $P$, and the bounds do not involve the heights of the equations of $V$, whence the uniformity in $n$ in Theorem~\ref{thm:box}. Theorem~\ref{thm:general} extends the statement to number fields and, with $B=0$ in \eqref{eq:logdef}, to projective varieties.

For curves, these bounds can be compared with those of the determinant method. Bombieri and Pila \cite{BP} showed that a geometrically integral curve of degree $d$ in $\A^2_\Q$ has $O_{d,\eps}(P^{1/d+\eps})$ integral points in a square of side $P$, and Heath-Brown \cite[Thm.~3]{HB} that such a curve in $\PP^2_\Q$ has $O_{d,\eps}(P^{2/d+\eps})$ rational points of height at most $P$. By Lemma~\ref{lem:curves}, a polynomial curve of degree $d$ has threshold $1/d$, and a projective curve of degree $d$ and geometric genus zero has threshold $2/d$. All other geometrically integral curves have threshold zero, and for them the exponent in Theorem~\ref{thm:general} is $\eps$. Unconditionally, Ellenberg and Venkatesh \cite[Thm.~1]{EV} obtained the exponent $2/d-\delta$ for curves of positive geometric genus in $\PP^2_\Q$, with $\delta=\delta(d)>0$.

For the level sets and for the weak Manin conjecture, only the following consequence of Theorem~\ref{thm:aff} and its projective analogue are needed.

\begin{corollary}\label{cor:excl}
Assume \eqref{eq:V} over $\Q$. Let $A\subset V(\Q)\cap\Z^s$, where $V\subset\A^s_\Q$ is a closed subset of degree at most $D$, and let $b\ge0$ be such that $\alog(Y)\le b$ for every geometrically integral closed subvariety $Y\subset V$ over $\Q$ with $A\cap Y_{\sm}\ne\varnothing$. Then,
\[
 \#\{x\in A:\norm{x}\le P\}\ll_{s,D,\eps}P^{b+\eps}\qquad\forall\eps>0,\ P\ge2.
\]
\end{corollary}

Summing \eqref{eq:aff} over the $U_i$ that meet $A$ proves the corollary. It also follows directly from Proposition~\ref{prop:witness}, which states that, for fixed $\gamma>0$ and sufficiently large $P$, every set $A$ of at least $P^{\gamma}$ integral points of $V$ with $\norm{x}\le P$ has a positive proportion of its points in the smooth locus of a geometrically integral subvariety $Y\subset V$ over $\Q$ of bounded degree with
\[
 \alog(Y)>\frac{\log|A|}{\log P}-\gamma.
\]
For the corollary, take $\gamma=\eps$. To pass from the proposition to a covering that serves all $P$, we show that the subvarieties of bounded degree whose threshold exceeds that of the ambient variety lie in a proper closed subset of bounded degree (Lemma~\ref{lem:envelope}), and argue by induction on the dimension. Both the lemma and the proposition use the constructibility of thresholds (Lemma~\ref{lem:strata}), which we deduce from the invariance of volumes in log smooth families \cite{HMX}.

For Theorem~\ref{thm:box}, we take $b=0$. In \S\ref{sec:local}, we show that, if $K_R+B$ failed to be pseudo-effective for a positive-dimensional subvariety of a level set with a smooth rational point, then the minimal model programme, the rational connectedness of log Fano varieties and a theorem of Esnault on models over $\Z_p$ would produce a nontrivial zero of $G_d$ modulo $p$.

The projective form of Theorem~\ref{thm:aff} gives the upper bound in the weak Manin conjecture. Let $X$ be a smooth, projective, geometrically integral and geometrically uniruled variety over $F$, and $L$ a big and nef $\Q$-divisor on $X$, with $a(X,L)\coloneqq\inf\{t\in\R:K_X+tL\text{ is pseudo-effective}\}$.

\begin{theorem}\label{thm:manin}
Assume \eqref{eq:V} over $F$, and fix a height $H_{L,F}$ attached to $L$. Then, $\exists U\subset X$ nonempty and open such that
\[
 \#\{x\in U(F):H_{L,F}(x)\le T\}\ll_{\eps}T^{a(X,L)+\eps}\qquad\forall\eps>0,\ T\ge2,
\]
where the implied constant may also depend on $X$, on $L$ and on the choice of the height.
\end{theorem}

This is the statement of \cite[Conj.~1.1]{Tan}. That $U$ can be chosen independently of $\eps$ is due to the theorem of Lehmann and Tanimoto on subvarieties with larger Fujita invariant \cite[Thm.~3.3]{LT}. In \S\ref{sec:manin}, we also treat del Pezzo surfaces and square values of ternary quartic forms.

Let $X$ instead be a smooth projective variety of nonnegative Kodaira dimension over $F$, and $L$ an ample divisor on $X$. Assuming Vojta's conjecture, and that varieties of negative Kodaira dimension are uniruled, McKinnon \cite[Thm.~4.2]{McK} showed that, $\forall\eps>0$, some nonempty open subset of $X$ contains $O_{\eps}(T^{\eps})$ rational points of height at most $T$. The second assumption is not needed for surfaces, and for K3 surfaces the bound is a conjecture of Batyrev and Manin. In the projective case, Theorem~\ref{thm:general} gives such a bound for every variety of threshold zero, uniformly in varieties of bounded degree.

\subsection*{Outline of the proof}
Suppose that Proposition~\ref{prop:witness} fails. Then, there are counterexamples $A$ with $P\to\infty$, for which the constant of the proposition may be taken arbitrarily large. After passing to a subsequence, we choose in each of them a subvariety $Y$ of bounded degree, and of the least possible dimension, containing a fixed positive proportion of the points, say $N$ of them. Proper closed subsets of $Y$ of bounded degree then contain $o(N)$ of these points, uniformly. Hence, the points and $Y$ have the same linear span in a Veronese embedding. This span determines $Y$, and it is a point $t$ of a Grassmannian with $h(t)=O(\log P)$, whatever the heights of the equations of the original variety. Moreover, almost all of the $N$ points are smooth on $Y$, so that the failure of the proposition gives $N\gg P^{a+\gamma}$, where $a$ is the threshold of $Y$. We may suppose that $a$ is also the threshold of the generic member of the family in which $t$ varies. For rational $c$ slightly larger than $a$, some multiple of $K_R+B+cH$ then has a nonzero section on a resolution of that member.

Next, $m$ of the points form one point $y$ on a resolution $R_m$ of the $m$-fold fibre power of the family, and off a proper closed subset the section gives
\[
 h_{K_{R_m}}(y)\ge-(mc+O(1))\log P-O_m(1).
\]
Here, the term $O(1)$ is independent of $m$, as neither the parameter $t$ nor the boundary is counted more than once. This bound can be improved by a congruence. Let $c<\lambda<\mu<a+\gamma$, let $\frp$ be a prime of norm $q\in[P^{\lambda},P^{\mu}]$, and suppose that the $m$ points reduce modulo $\frp$ into one hyperplane over the residue field, which we lift to a hyperplane $\Lambda$ with $h(\Lambda)\le O(\log P)+O_m(1)$. Over a smooth open subset of the base, consider the open subset of the product of $R_m$ with the dual projective space on which the family is smooth at the entries and $\Lambda$ contains none of the embedded tangent spaces of the member at the entries. There, the $m$ incidence conditions define a smooth subvariety of codimension $m$. Blowing up its closure, and resolving singularities away from the open subset, we obtain a smooth projective variety $W$ with an exceptional divisor $E$. We choose the tuple and the lift so that $(y,\Lambda)$ lies in the open subset and off the centre, while its reduction lies on the centre. Then, the section through the point $w$ of $W$ above $(y,\Lambda)$ meets $E$ in the fibre above $\frp$ (Figure~\ref{fig:blowup}), whence $h_E(w)\ge\log q-O_m(1)$. As $E$ has multiplicity $m-1$ in $K_W$, and the canonical class of the dual projective space contributes a negative multiple of $h(\Lambda)$,
\[
 h_{K_W}(w)\ge\left((m-1)\lambda-mc-O(1)\right)\log P-O_m(1),
\]
where the term $O(1)$ is again independent of $m$. On the other hand, for a suitable big line bundle $L$ on $W$, the height $h_L(w)$ is $O(\log P)+O_m(1)$ in the affine case, and at most \mbox{$(m+O(1))\log P$}${}+O_m(1)$ in the projective case. Taking $\eta=1$ in the former and $\eta<\lambda-c$ in the latter, we contradict \eqref{eq:V} for $m$ and then $P$ large (see \eqref{eq:balance}).

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
 \begin{scope}
  \foreach \u in {0.9,1.8,4.7}
   \draw[black!22] (\u,0.3)--(\u,3.3);
  \filldraw[fill=black!8,draw=black!40] (3.05,0.45)--(3.95,0.95)--(3.95,3.55)--(3.05,3.05)--cycle;
  \draw[thick,->] (0,0)--(5.5,0) node[right]{$\Spec\OOF$};
  \draw (3.5,0.08)--(3.5,-0.08) node[below]{$\frp$};
  \draw[black!55,line width=1.1pt] (3.05,2.66)--(3.95,1.60);
  \draw[thick] (0.2,3.2) .. controls (1.3,3.15) and (2.4,2.75) .. (3.185,2.501)
               .. controls (3.9,2.28) and (4.5,2.75) .. (5.2,2.95);
  \draw[thick] (0.2,2.5) .. controls (1.3,2.45) and (2.6,2.4) .. (3.392,2.257)
               .. controls (4.0,2.15) and (4.6,2.3) .. (5.2,2.3);
  \draw[thick] (0.2,1.7) .. controls (1.3,1.75) and (2.8,1.95) .. (3.608,2.003)
               .. controls (4.2,2.04) and (4.7,1.85) .. (5.2,1.75);
  \draw[thick] (0.2,0.9) .. controls (1.3,0.95) and (3.0,1.5) .. (3.815,1.759)
               .. controls (4.15,1.865) and (4.6,1.25) .. (5.2,0.95);
  \foreach \p in {(3.185,2.501),(3.392,2.257),(3.608,2.003),(3.815,1.759)}
   \fill \p circle (1.6pt);
  \node[left] at (0.2,3.2) {$x^{(1)}$};
  \node[left] at (0.2,2.5) {$x^{(2)}$};
  \node[left] at (0.2,1.7) {$x^{(3)}$};
  \node[left] at (0.2,0.9) {$x^{(4)}$};
  \node at (4.22,1.33) {$\overline\Lambda$};
  \node at (2.7,3.95) {in a model of $\mcY$};
 \end{scope}
 \begin{scope}[xshift=7.7cm]
  \foreach \u in {0.9,1.8,2.7,4.5}
   \draw[black!22] (\u,0.3)--(\u,3.3);
  \draw[densely dashed] (3.6,0.3)--(3.6,3.3);
  \draw[thick,->] (0,0)--(5.5,0) node[right]{$\Spec\OOF$};
  \draw (3.6,0.08)--(3.6,-0.08) node[below]{$\frp$};
  \draw[line width=2.2pt,black!45] (0.2,1.25) .. controls (1.8,1.35) and (3.0,1.15) .. (3.6,1.2)
               .. controls (4.2,1.25) and (4.8,1.3) .. (5.2,1.2) node[right,black]{$\mcE$};
  \draw[thick] (0.2,2.9) .. controls (1.6,2.8) and (2.9,1.75) .. (3.6,1.2)
               .. controls (4.1,0.8) and (4.7,0.6) .. (5.2,0.55);
  \fill (3.6,1.2) circle (1.7pt);
  \node[left] at (0.2,2.9) {$\overline w$};
  \node at (2.7,3.95) {in $\mcW$};
 \end{scope}
\end{tikzpicture}
\caption{Left: $m=4$ points $x^{(j)}$ of one member of the family $\mcY$, viewed as sections of an integral model over $\Spec\OOF$, whose reductions modulo $\frp$ lie on a hyperplane $\overline\Lambda$ of the fibre above $\frp$. Right: the closure $\overline w$ of the corresponding point $w$ of the blow-up meets the closure $\mcE$ of the exceptional divisor in the fibre above $\frp$, which contributes at least $\log\Norm\frp$ to $h_E(w)$.}
\label{fig:blowup}
\end{figure}

McKinnon's proof \cite{McK} rests on a repulsion principle. Applying Vojta's conjecture to $X\times X$ and its diagonal, he shows that two rational points of height at most $T$ in a suitable open subset of $X$ are at distance $\gg_{\eps}T^{-\eps}$ from each other at an archimedean place, which limits their number. Here, the analogue would be to blow up the small diagonal of the fibre power, and to use points that are congruent modulo $\frp$. The heights balance in the same way, for primes of norm about $P^{\theta}$ with $c<\theta\dim Y<a+\gamma$. However, the points of a populous residue class need not be in general position. Take the points of $\Z^2\cap([1,P]\times[1,P^{\alpha}])$ with $0<\alpha<1$, and a prime $q>P^{\alpha}$. Any two of them that are congruent modulo $q$ have the same second coordinate, however large $P^{1+\alpha}/q^2$ may be. A hyperplane, on the other hand, can be chosen freely.

We must also keep $(y,\Lambda)$ away from the image of the exceptional set of \eqref{eq:V}, and from a few other closed subsets. None of these involves $P$, only $m$. We therefore fix $m$, and a polynomial vanishing on all of them, before the prime is chosen. For $\Lambda$, we then have a grid of lifts to choose from, and for the $m$ points all those that reduce into the hyperplane. A good choice exists as long as these points span the same space as $Y$, in characteristic zero, under the monomial map of the same degree as the polynomial. That there are such a prime and hyperplane is the content of Lemma~\ref{lem:selection}. Its proof first applies the product formula to an evaluation determinant at random points, to see that few points lie in large residue classes (cf.\ the inverse sieve problem \cite{Walsh}), and then finds the hyperplane by a second moment computation in isotropic coordinates.

\section{Thresholds}\label{sec:thresholds}

In \S\ref{sec:thresholds}--\S\ref{sec:height}, we fix a number field $F$, with ring of integers $\OOF$, and an integer $s\ge1$. Two cases are treated in parallel. The ambient space is $\A^s=\PP^s\setminus\{x_0=0\}$ in the \emph{affine case}, and $\PP^s$ in the \emph{projective case}. By an \emph{integral} point we mean a point of $\OOF^s$ in the affine case, and any $F$-point in the projective case. Heights of points are always taken in $\PP^s(F)$, with respect to the multiplicative height $H_F$. For a locally closed subset $U$ of the ambient space over $F$ and $P\ge1$, we write
\[
 N_U(P)\coloneqq\#\{x\in U(F):x\text{ is integral and }H_F(x)\le P\},
\]
which is the function of \S\ref{sec:intro} in the affine case over $\Q$, since $H_\Q(x)=\max(1,\norm{x})$ for $x\in\Z^s$. Implied constants are allowed to depend on $F$, on $s$ and on the parameters that the statement in question fixes. Other dependences are shown by subscripts.

Varieties are integral separated schemes of finite type over a field, and closed subsets are given their reduced structures. Dimensions and degrees are geometric, the degree of a closed subset of the ambient space being that of \S\ref{sec:intro}. A \emph{subvariety} is a closed subvariety $Y$ of the ambient space over a field containing $F$. Its closure in $\PP^s$ is $\overline Y$, and its \emph{boundary} is $\overline Y\setminus Y$.

A divisor on a smooth variety over a field $K$ of characteristic zero has \emph{strict normal crossings} if it has simple normal crossings over an algebraic closure $\Kbar$ and its prime components over $K$ are smooth. For a geometrically integral subvariety $Y$ of positive dimension, Hironaka's theorem \cite{Hi} gives a projective resolution of singularities $R\to\overline Y$ on which the reduced inverse image $B$ of the boundary is a divisor with strict normal crossings. Such an $R$ is called an \emph{admissible resolution}, and $H$ denotes the pullback to $R$ of the hyperplane class, which is big and nef. The \emph{threshold} $\alog(Y)$ is given by \eqref{eq:logdef} in both cases, with $\alog(Y)\coloneqq0$ when $Y$ is a point. In the projective case, $B=0$, so that $\alog(Y)=\max(0,a(Y,H))$, where 
\[
a(Y,H)\coloneqq\inf\{t\in\R:K_R+tH\text{ is pseudo-effective}\}
\]
is the Fujita invariant of $Y$. Pseudo-effectivity is invariant under extension of the ground field, and a pseudo-effective class plus a big class is big.

\begin{lemma}\label{lem:pull}
Let $g\colon R'\to R$ be a dominant, generically finite morphism of smooth varieties over a field of characteristic zero, and let $B\subset R$ and $B'\subset R'$ be reduced divisors with simple normal crossings such that $g^{-1}(B)\subset B'$.
\begin{enumerate}
\item[(i)] The determinant of the logarithmic differential $g^*\Omega^1_R(\log B)\to\Omega^1_{R'}(\log B')$ of $g$ is a nonzero section $\delta$ of $K_{R'}+B'-g^*(K_R+B)$.
\item[(ii)] Suppose that $g$ is proper and birational, that $B'=g^{-1}(B)_{\mathrm{red}}$, and that $T$ is a $\Q$-divisor on $R$ with $\ell T$ integral for some $\ell\in\Z_{\ge1}$. Then, $\sigma\mapsto\delta^{\ell}g^*\sigma$ maps the sections of $\ell(K_R+B+T)$ bijectively onto those of $\ell(K_{R'}+B'+g^*T)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Since $g^{-1}(B)\subset B'$, the pullback of a logarithmic form on $(R,B)$ is logarithmic on $(R',B')$, which defines the homomorphism in (i) between vector bundles of the same rank. At the generic point of $R'$, where $g$ is \'etale, it is an isomorphism, and so $\delta\ne0$. Under the hypotheses of (ii), $\exists Z\subset R$ closed of codimension at least two over whose complement $g$ is an isomorphism, and $\delta$ does not vanish over $R\setminus Z$. For a section $\sigma'$ of $\ell(K_{R'}+B'+g^*T)$, there is thus a unique section $\sigma$ of $\ell(K_R+B+T)$ on $R\setminus Z$ with $\sigma'=\delta^{\ell}g^*\sigma$ over $R\setminus Z$. It extends to $R$, and the equality then holds on all of $R'$.
\end{proof}

\begin{lemma}\label{lem:threshold}
Let $R\to\overline Y$ be an admissible resolution of a geometrically integral subvariety $Y$ of dimension $r\ge1$ over a field of characteristic zero, with $B$ and $H$ as above. Then,
\[
 \alog(Y)=\inf\{t\in\Q_{\ge0}:\exists\ell\in\Z_{\ge1}\text{ with }\ell t\in\Z\text{ and } H^0(R,\OO_R(\ell(K_R+B+tH)))\ne0\},
\]
where the set on the right contains every rational $t>\alog(Y)$ and, like $\alog(Y)$ itself, is the same for all admissible resolutions. Moreover, $\alog(Y)\le r+1$.
\end{lemma}

\begin{proof}
Project $\overline Y$ to $\PP^r$ from a general linear subspace. The projection is finite, so that its composite with $R\to\overline Y$ is a generically finite morphism $\varphi\colon R\to\PP^r$ with $\varphi^*\OO(1)=H$. Applying Lemma~\ref{lem:pull}(i) to $\varphi$, with both boundaries empty, we get a nonzero section of $K_R+(r+1)H$, which is also a section of $K_R+B+(r+1)H$. In particular, $r+1$ is an element of the set in the lemma and of the set in \eqref{eq:logdef}. Write $a$ for the infimum in \eqref{eq:logdef}, taken on $R$. Every $t$ in the set of the lemma satisfies $t\ge a$, because $K_R+B+tH$ is then pseudo-effective. In the other direction, if $t>a$ is rational, then $K_R+B+tH$ is the sum of a pseudo-effective class and a positive multiple of the big class $H$. Such a class is big, and therefore $t$ is in the set. As for the independence of $R$, we dominate two admissible resolutions by a third, and apply Lemma~\ref{lem:pull}(ii) with $T=tH$ to compare each of them with it.
\end{proof}

For curves, the threshold can be computed directly.

\begin{lemma}\label{lem:curves}
Let $Y$ be a geometrically integral subvariety of dimension one over a field $K$ of characteristic zero. Let $R$, $g$ and $h$ be the smooth projective model of $Y$, its genus and the number of its geometric points over the boundary of $Y$, respectively. Then,
\[
 \alog(Y)=\max\left(0,\,\frac{2-2g-h}{\deg Y}\right).
\]
In the affine case, $\alog(Y)>0$ precisely when $Y_{\Kbar}$ is the image of a nonconstant polynomial map $\A^1\to\A^s$. If so, then $\alog(Y)=1/\deg Y$, and $\exists f\in K[t]^s$ with $\max_i\deg f_i=\deg Y$ mapping $\A^1_K$ birationally onto $Y$.
\end{lemma}

\begin{proof}
On the normalisation $R$ of $\overline Y$, which is an admissible resolution, $K_R+B$ and $H$ have degrees $2g-2+h$ and $\deg Y$, respectively, and a class is pseudo-effective precisely when its degree is nonnegative, whence the formula. Suppose that we are in the affine case. Then, $h\ge1$, so that the threshold is positive exactly when $g=0$ and $h=1$. The point of $R$ at infinity is then $K$-rational, whence $R\cong\PP^1_K$, and its complement $\A^1_K$ maps birationally onto $Y$, by some $f\in K[t]^s$. A general hyperplane meets $Y$ in $\max_i\deg f_i$ points. Conversely, a nonconstant polynomial map onto $Y_{\Kbar}$ extends to a surjection $\PP^1\to R_{\Kbar}$ under which only $\infty$ lies over the boundary, and so $g=0$ and $h=1$.
\end{proof}

Thresholds are constructible in families. To state this, we identify a subvariety with its closure in $\PP^s$, so that in the affine case the subvarieties are the closed subvarieties of $\PP^s$ not contained in the hyperplane at infinity.

\begin{lemma}\label{lem:strata}
Let $S$ be a scheme of finite type over a field of characteristic zero, and let $\mcY\subset S\times\PP^s$ be a closed subset whose fibres $Y_\sigma$, $\sigma\in S$, are geometrically integral subvarieties of positive dimension. Then, $S$ is the union of finitely many locally closed subsets on each of which $\alog(Y_\sigma)$ is constant.
\end{lemma}

\begin{proof}
By noetherian induction, we may suppose that $S$ is a smooth variety, and it suffices to find a nonempty open subset of $S$ on which the threshold is constant. Let $K$ be the function field of $S$, and $R_K$ an admissible resolution of the generic fibre of $\mcY\to S$, with boundary $B_K$. The linear system $|(s+2)H|$ on $R_K$ is base-point-free, and $K$ is infinite. By Bertini's theorem \cite[Cor.~III.10.9]{Har}, applied over $\Kbar$ on $R_K$ and on each stratum of $B_K$, it has a smooth member $A_K$ over $K$ such that $B_K+A_K$ is a reduced divisor with strict normal crossings. The prime components of $B_K+A_K$ over $K$ and their intersections are thus smooth over $K$. Shrinking $S$, we can therefore spread these data out to a projective morphism $\mathcal R\to\mcY$ and divisors $\mathcal B$ and $\mathcal A\sim(s+2)H$ on $\mathcal R$, in such a way that $\mathcal R$ and all strata of $\mathcal B+\mathcal A$ are smooth over $S$ and every $\mathcal R_\sigma\to Y_\sigma$ is an admissible resolution with boundary $\mathcal B_\sigma$.

Now fix $t\in\Q\cap(0,s+2)$, and consider the pair $(\mathcal R,\Delta_t)$ with $\Delta_t\coloneqq\mathcal B+t\mathcal A/(s+2)$. It is log canonical and has simple normal crossings over $S$ in the sense of \cite[\S2.1]{HMX}. On a fibre $\mathcal R_\sigma$, the divisor $K_{\mathcal R}+\Delta_t$ restricts to one that is $\Q$-linearly equivalent to $K_{\mathcal R_\sigma}+\mathcal B_\sigma+tH$, and we denote its volume by $v_\sigma(t)$. Over an algebraically closed ground field, $v_\sigma(t)$ does not vary as $\sigma$ runs through the closed points of a connected component of $S$, by \cite[Thm.~1.8(3)]{HMX}. For arbitrary $\sigma,\sigma'\in S$, we extend scalars to an algebraically closed field $k'$ into which both residue fields embed. The two fibres then lie over closed points of $S_{k'}$, and any two connected components of $S_{k'}$ are mapped to each other by automorphisms of $k'$ over the ground field. Since neither field extensions nor such automorphisms affect volumes, $v_\sigma(t)=v_{\sigma'}(t)$. Finally, $\alog(Y_\sigma)\le s+1$ by Lemma~\ref{lem:threshold}, and $v_\sigma(t)$ is positive for $t>\alog(Y_\sigma)$, where $K_{\mathcal R_\sigma}+\mathcal B_\sigma+tH$ is big, and zero for $t<\alog(Y_\sigma)$, where it is not pseudo-effective. Thus, $\alog(Y_\sigma)=\inf\{t\in\Q\cap(0,s+2):v_\sigma(t)>0\}$ is the same for all $\sigma$.
\end{proof}

Next, we describe the families that parametrise closed subsets of bounded degree. Let $W\subset\PP^s$ be a nonempty closed subset of degree at most $D'$. As a set, it is cut out by forms of degree $D'$. Indeed, for $x\notin W$, the cones over the components of $W$ with general vertices are hypersurfaces containing these components but not $x$, and the product of their equations, times a power of a linear form not vanishing at $x$, has degree $D'$. Hence, $W=\nu^{-1}(\Lambda)$, where $\nu$ is the Veronese embedding of degree $D'$ and $\Lambda$ the linear span of $\nu(W)$, which is spanned by $\dim\Lambda+1$ points of $\nu(W)$. In the Grassmannian of linear subspaces of a given dimension, the subspaces $\Lambda$ spanned by points of $\Lambda\cap\nu(\PP^s)$ form a constructible subset, by Chevalley's theorem. By generic flatness and noetherian induction, it is a finite union of locally closed subsets $S$ over $\Q$ such that the \emph{incidence family} $\{(\Lambda,x):\Lambda\in S,\ \nu(x)\in\Lambda\}$, with its reduced structure, is flat over $S$ with geometrically reduced fibres. In such a family, geometric integrality of the fibres is a constructible condition \cite[Thm.~9.7.7]{EGA4}, the dimension and the degree of the geometrically integral fibres are locally constant, and the singular loci of the fibres are the fibres of the locus where the family is not smooth over $S$. Refining the subsets $S$ by Lemma~\ref{lem:strata}, we may therefore suppose that, over each of them, either no fibre is the closure of a geometrically integral subvariety, or every fibre is, with the same dimension, degree and threshold. The subsets $S$ so obtained, for all dimensions of $\Lambda$, are the \emph{strata} for $D'$. Every nonempty closed subset of $\PP^s$ of degree at most $D'$ is a fibre of the incidence family over one of them, though fibres of larger degree also occur. The singular loci of the fibres have degree bounded in terms of $s$ and $D'$, inclusions between fibres are constructible conditions on the parameters, and the thresholds of the geometrically integral subvarieties of degree at most $D'$ take finitely many values.

In a given variety, the subvarieties of bounded degree with larger threshold are not dense.

\begin{lemma}\label{lem:envelope}
Let $D,D_3\ge1$. Among the pairs $(V,x)$ formed by a geometrically integral subvariety $V$ of degree at most $D$ and a point $x\in V$, there is a constructible set $\mcE$, defined over $F$, with the following property. If $V$ is such a subvariety over a field $K\supset F$, then the fibre $\mcE_V\subset V$ of $\mcE$ contains every geometrically integral subvariety $Y\subset V_{\Kbar}$ with $\deg Y\le D_3$ and $\alog(Y)>\alog(V)$, and the closure of $\mcE_V$ is a proper closed subset of $V$, defined over $K$, whose degree is bounded in terms of $s$, $D$ and $D_3$.
\end{lemma}

\begin{proof}
Consider the pairs $(V,Y)$ in which $V$ is as in the statement and $Y\subset V$ is a geometrically integral subvariety of positive dimension with $\deg Y\le D_3$. They are parametrised by pairs of points in those strata for $D$ and for $D_3$ whose fibres are subvarieties of the required dimensions and degrees. On a product of two such strata, the inclusion $Y\subset V$ is a constructible condition, and $\alog(V)$ and $\alog(Y)$ are constant. Hence, the pairs with $\alog(Y)>\alog(V)$ form a constructible set $\Pi$, and so do the pairs $(V,x)$ with $x\in Y$ for some $(V,Y)\in\Pi$, by Chevalley's theorem. Let $\mcE$ be the latter set. Its fibre $\mcE_V$ is a union of boundedly many locally closed subsets, defined over $K$ by equations and inequations of bounded degree, and so its closure is defined over $K$ and has bounded degree, by B\'ezout's theorem.

Suppose that $\mcE_V$ is dense in $V$ for some $V$, where we may take $K$ to be algebraically closed. The subvarieties $Y\subset V$ with $(V,Y)\in\Pi$ form finitely many families over integral bases, each inside one stratum for $D_3$, so that $\dim Y$ and $\alog(Y)$ are constant in each family. Hence, the members $Y_\sigma$, $\sigma\in S$, of one of these families cover a dense subset of $V$. Let $r$ and $a_1>\alog(V)$ be their dimension and threshold, respectively. The total space of the family dominates $V$, and at a general point of it the differential of the map to $V$ is surjective, and injective on the tangent space of the member. Replacing $S$ by a general subvariety of dimension $\dim V-r$ through the corresponding point, we may therefore suppose that this map is generically finite as well.

Fix an admissible resolution $\widetilde V\to\overline V$, with boundary $B_V$, some $t\in\Q\cap(\alog(V),a_1)$ and, by Lemma~\ref{lem:threshold}, a nonzero section $\theta$ of $\ell(K_{\widetilde V}+B_V+tH)$ for a suitable $\ell\ge1$. Shrinking $S$, and resolving the total space together with its rational map to $\widetilde V$, we obtain a smooth variety $\mathcal R$ that is smooth over $S$, with fibres $\mathcal R_\sigma$ that are admissible resolutions of the $Y_\sigma$, a generically finite dominant morphism $g\colon\mathcal R\to\widetilde V$, and a reduced divisor $\mathcal B\supset g^{-1}(B_V)$ on $\mathcal R$ with simple normal crossings whose restriction to each fibre is the boundary $B_\sigma$. By Lemma~\ref{lem:pull}(i), $\delta^{\ell}g^*\theta$ is a nonzero section of $\ell(K_{\mathcal R}+\mathcal B+tg^*H)$. As the normal bundle of a fibre is trivial, its restriction to a general fibre is a nonzero section of $\ell(K_{\mathcal R_\sigma}+B_\sigma+tH)$, whence $a_1=\alog(Y_\sigma)\le t$, by Lemma~\ref{lem:threshold}. This is a contradiction.
\end{proof}

\section{The counting theorem}\label{sec:counting}

In the setting of \S\ref{sec:thresholds}, the results of \S\ref{sec:intro} on integral points read as follows.

\begin{theorem}\label{thm:general}
Assume \eqref{eq:V} over $F$. Then, Theorem~\ref{thm:aff} and Corollary~\ref{cor:excl} hold in the affine case and in the projective case, for closed subsets $V$ of the ambient space over $F$ and sets $A$ of integral points of $V(F)$. Here, $F$ takes the place of $\Q$, the function $N_U$ is that of \S\ref{sec:thresholds}, the heights $H_F(x)$ replace the norms $\norm{x}$, and the constants depend also on $F$.
\end{theorem}

Both assertions follow from the next proposition, which is proved in \S\ref{sec:family} and \S\ref{sec:height}.

\begin{proposition}\label{prop:witness}
Assume \eqref{eq:V} over $F$, and let $D\ge1$ and $\gamma>0$. In either case, $\exists C\ge2$ with the following property. If $V$ is a closed subset of the ambient space over $F$ of degree at most $D$, $P\ge C$, and $A\subset V(F)$ is a set of integral points of height at most $P$ with $|A|\ge P^{\gamma}$, then there is a geometrically integral subvariety $Y\subset V$ over $F$ with $\dim Y\ge1$ and
\begin{equation}\label{eq:witness}
 \deg Y\le C,\qquad|A\cap Y_{\sm}(F)|\ge|A|/C,\qquad\alog(Y)>\frac{\log|A|}{\log P}-\gamma.
\end{equation}
\end{proposition}

\begin{proof}[Proof of Theorem~\ref{thm:general}, assuming Proposition~\ref{prop:witness}]
Let $C$ be the constant of the proposition for $D$ and $\gamma=\eps$. In Corollary~\ref{cor:excl}, it suffices to impose the hypothesis on the subvarieties $Y$ of positive dimension and of degree at most $C$. Indeed, let $P\ge C$ and $A_P\coloneqq\{x\in A:H_F(x)\le P\}$. If $|A_P|\ge P^{b+\eps}$, then the proposition provides such a $Y$, meeting $A$ in a smooth point, with $\alog(Y)>\log|A_P|/\log P-\eps\ge b$. For $P<C$, we appeal to Northcott's theorem.

We prove Theorem~\ref{thm:aff} for all $D$ by induction on $\dim V$. If $\dim V=0$, we take the points of $V(F)$, of which there are at most $D$, as $Y_i=U_i$. Let $\dim V\ge1$. The induction hypothesis applies to the union of the components of $V$ of smaller dimension, and we consider in turn each of the at most $D$ irreducible components $V'$ of $V$ over $F$ of dimension $\dim V$. If $V'$ is not geometrically irreducible, then its geometric components are conjugate over $F$, so that $V'(F)$ lies in their intersection, and hence in the singular locus of $V'$. The induction hypothesis applies to this locus, which has smaller dimension and bounded degree. We may therefore suppose that $V'$ is geometrically integral. Let $E$ be the closure of the set $\mcE_{V'}$ of Lemma~\ref{lem:envelope} for $D_3=C$, and put $U\coloneqq V'_{\sm}\setminus E$, a nonempty open subset of $V'$. Every geometrically integral subvariety $Y\subset V'$ with $\deg Y\le C$ and $\alog(Y)>\alog(V')$ lies in $E$, and so none of them meets $U$. By the first part of the proof, applied to $V'$ and to the integral points of $U(F)$ with $b=\alog(V')$, the pair $(V',U)$ therefore satisfies \eqref{eq:aff}. The complement $V'\setminus U$ has smaller dimension and bounded degree, and it is covered by the induction hypothesis.
\end{proof}

\section{A congruence that keeps the span}\label{sec:family}

Fix one of the two cases, and fix $D$ and $\gamma$. Suppose that Proposition~\ref{prop:witness} is false. Taking $C=2,\,3,\,\dots$ in turn, we find a sequence of triples $(V,P,A)$ as in the statement, with $P\to\infty$, such that, for any fixed $C$, only finitely many of them admit a geometrically integral subvariety $Y\subset V$ over $F$ of positive dimension satisfying \eqref{eq:witness}. Below, we pass to subsequences freely and keep the notation. Whatever depends on the term carries a subscript $P$. Asymptotic notation refers to the limit along the sequence, with implied constants uniform in the term.

We first minimise the dimension. Consider the integers $r$ for which one can find $D_1\ge1$, $\kappa>0$ and a subsequence such that, for each of its terms, some geometrically integral subvariety $Y_P\subset V$ of dimension $r$ over an algebraic closure of $F$ satisfies $\deg Y_P\le D_1$ and $|A\cap Y_P|\ge\kappa|A|$. There are such integers, as $V$ has at most $D$ geometric irreducible components, and we take $r$ to be the least of them. We fix the corresponding data, and put $A_P\coloneqq A\cap Y_P$ and $N\coloneqq|A_P|$. Then, $N\ge\kappa P^{\gamma}$, whence $r\ge1$, and
\begin{equation}\label{eq:diffuse}
 \max\{|A_P\cap W|:W\subsetneq Y_P\text{ closed},\ \deg W\le D'\}=o(N) \qquad\text{for each fixed }D'\ge1.
\end{equation}
Otherwise, along a subsequence, a geometric irreducible component of such a $W$ would contain a fixed positive proportion of the points of $A$, and its dimension would be less than $r$.

Let $\nu$ be the Veronese embedding of $\PP^s$ of degree $D_1$, and $\Lambda_P$ the linear span of $\nu(Y_P)$, so that $\overline Y_P=\nu^{-1}(\Lambda_P)$, by \S\ref{sec:thresholds}. For large $P$, the set $\nu(A_P)$ spans $\Lambda_P$, since a hyperplane containing $\nu(A_P)$ but not $\nu(Y_P)$ would cut out on $Y_P$ a proper closed subset of degree at most $D_1^2$ containing $A_P$, contrary to \eqref{eq:diffuse}. Hence, $\Lambda_P$ and $Y_P$ are defined over $F$. As the singular locus of $Y_P$ has bounded degree, \eqref{eq:diffuse} also gives $|A_P\cap(Y_P)_{\sm}|=(1-o(1))N$. Thus, $Y_P$ satisfies the first two conditions in \eqref{eq:witness} with a constant independent of $P$, and so it violates the third.

Passing to a subsequence, we may suppose that $e\coloneqq\dim\Lambda_P$ does not depend on $P$, and that the points $t_P$ of the Grassmannian $\mathbb G$ of $e$-dimensional linear subspaces that correspond to the $\Lambda_P$ lie in one stratum $S$ for $D_1$, in the sense of \S\ref{sec:thresholds}. All fibres of the incidence family over $S$ are then closures of geometrically integral subvarieties of dimension $r$ with the same threshold $a$. Thus, $\alog(Y_P)=a$, and the failure of the third condition in \eqref{eq:witness} gives $|A|\ge P^{a+\gamma}$, whence
\begin{equation}\label{eq:small}
 N\gg P^{a+\gamma}.
\end{equation}
The point $t_P$ is defined over $F$, and its Pl\"ucker coordinates are the maximal minors of a matrix whose rows are $e+1$ points of $\nu(A_P)$ spanning $\Lambda_P$, each of height at most $P^{D_1}$. Hence,
\begin{equation}\label{eq:parameter}
 h_{A_0}(t_P)\le C_1\log P+O(1),\qquad C_1\coloneqq(e+1)D_1,
\end{equation}
where $A_0$ is the hyperplane class of the Pl\"ucker embedding of $\mathbb G$.

Let $T\subset\mathbb G$ be a closed subvariety over $F$ of least dimension among those containing $t_P$ for infinitely many terms, and pass to the subsequence of these terms. No proper closed subset of $T$ contains $t_P$ for infinitely many $P$: the Zariski closure of these points would be defined over $F$, and a component of it would contradict the choice of $T$. In particular, only finitely many $t_P$ are singular points of $T$, and we conclude as in \S\ref{sec:counting} that $T$ is geometrically integral. Moreover, the $t_P$ are dense in $T$ and lie in the locally closed subset $S\cap T$, which therefore contains a dense open subset of $T$. We choose such a subset $T^\circ$ inside $T_{\sm}$. Let $\mcY\subset T\times\PP^s$ be the closure of $\{(t,x):t\in T^\circ,\ \nu(x)\in\Lambda_t\}$, where $\Lambda_t$ is the linear subspace corresponding to $t$. Over $T^\circ$, it is obtained from the incidence family over $S$ by base change. It is thus flat there, and every fibre is the closure of a geometrically integral subvariety of dimension $r$ and threshold $a$. For large $P$, we have $t_P\in T^\circ$, and the fibre of $\mcY$ over $t_P$ is $\overline Y_P$. In particular,
\begin{equation}\label{eq:generic}
 \text{the geometric generic fibre of }\mcY\to T\text{ has threshold }a.
\end{equation}

We now fix coordinates and an integral structure. Let $t=(t_1,\,\dots,\,t_M)$ be affine coordinates on the complement of a coordinate hyperplane of the Pl\"ucker space that does not contain $T$. In the projective case, we renumber the coordinates of $\PP^s$ so that the hyperplane $x_0=0$ does not contain the generic fibre of $\mcY\to T$. In both cases, $x=(x_1,\,\dots,\,x_s)$ are the affine coordinates on $\A^s=\{x_0\ne0\}$, and $\mcY_0\coloneqq\mcY\cap(\A^M\times\A^s)$ is a closed subset of $\A^{M+s}$. We choose $J\in\OOF[t,x]$, not vanishing identically on $\mcY_0$, such that the projection to $T$ of
\[
 \Omega\coloneqq\{(t,x)\in\mcY_0:J(t,x)\ne0\}
\]
is smooth with image in $T^\circ$. For large $P$, the fibre $\Omega_P$ of $\Omega$ over $t_P$ is then a dense open subset of $Y_P$ whose complement has bounded degree, and by \eqref{eq:diffuse} all but $o(N)$ points of $A_P$ lie in $\Omega_P$.

Let $\frp$ be a prime of $\OOF$, with local ring $\OO_\frp\subset F$, residue field $k(\frp)$ and norm $\Norm\frp=|k(\frp)|$. We say that $(t,x)\in\Omega(F)$ \emph{reduces into $\Omega$ modulo $\frp$} if the coordinates of $t$ and $x$ lie in $\OO_\frp$ and $J(t,x)\in\OO_\frp^\times$. Its reduction $(\overline t,\overline x)$ is then a $k(\frp)$-point of the scheme $\Omega_{\OOF}\coloneqq\overline{\mcY}_0\cap\{J\ne0\}$, where $\overline{\mcY}_0$ is the scheme-theoretic closure of $\mcY_0$ in $\A^{M+s}_{\OOF}$. Let $\mathcal T$ be the scheme-theoretic closure of $T\cap\A^M$ in $\A^M_{\OOF}$. By spreading out \cite[\S8]{EGA4}, $\exists M_0\in\Z_{\ge1}$ such that the projection $\Omega_{\OOF}\to\mathcal T$ is smooth of relative dimension $r$ over $\OOF[1/M_0]$. Thus, if $\frp\nmid M_0$ and $(t,x)$ reduces into $\Omega$ modulo $\frp$, then the fibre of this projection through $(\overline t,\overline x)$ is smooth of dimension $r$, and we say that an affine hyperplane $\overline\Lambda\subset\A^s$ over $k(\frp)$ is \emph{transverse at $\overline x$} if it contains $\overline x$, but not the embedded tangent space of this fibre at $\overline x$.

Finally, for an integer $D_2\ge1$ and $x\in\A^s$, let $v(x)$ be the vector of the $h$ monomials of degree at most $D_2$ in $x_1,\,\dots,\,x_s$. The \emph{monomial space} of $Y_P$ is the span of $\{v(x):x\in Y_P\cap\A^s\}$. Thus, a subset of $Y_P\cap\A^s$ spans the monomial space, in the sense that the corresponding vectors do, if and only if every polynomial of degree at most $D_2$ vanishing on it vanishes on $Y_P$. We fix $\lambda,\mu\in\R$ with $a<\lambda<\mu<a+\gamma$.

\begin{lemma}\label{lem:selection}
Let $D_2\ge1$. For all sufficiently large $P$, $\exists\frp\nmid M_0$ prime in $\OOF$ with $P^{\lambda}\le\Norm\frp\le P^{\mu}$ and an affine hyperplane $\overline\Lambda\subset\A^s$ over $k(\frp)$ such that the monomial space of $Y_P$ is spanned by
\[
 \{x\in A_P\cap\Omega_P:(t_P,x)\text{ reduces into }\Omega\text{ modulo }\frp,\ \overline\Lambda\text{ is transverse at }\overline x\}.
\]
\end{lemma}

\begin{proof}
We discard the points of $A_P$ outside $\Omega_P$, keeping the notation $A_P$ and $N$. This affects neither \eqref{eq:diffuse} nor \eqref{eq:small}. A prime $\frp\nmid M_0$ is \emph{in range} if $P^{\lambda}\le\Norm\frp\le P^{\mu}$, and $x\in A_P$ is \emph{good at $\frp$} if $(t_P,x)$ reduces into $\Omega$ modulo $\frp$. The coordinates of $t_P$ and of $x$, and the nonzero number $J(t_P,x)$, have logarithmic heights $O(\log P)$, by \eqref{eq:parameter}. By the product formula, each point of $A_P$ is therefore good at all but $O(1)$ primes in range. We give $\frp$ the weight $w_\frp\coloneqq\log\Norm\frp/\Norm\frp$. By the prime ideal theorem,
\begin{equation}\label{eq:mertens}
 \sum_{\frp\text{ in range}}w_\frp=(\mu-\lambda+o(1))\log P,
\end{equation}
whereas
\begin{equation}\label{eq:bad}
 \sum_{\frp\text{ in range}}w_\frp\,\#\{x\in A_P:x\text{ is not good at }\frp\}\ll N\max_\frp w_\frp=o(N).
\end{equation}
For $\frp$ in range, a \emph{class} at $\frp$ consists of the $x\in A_P$ that are good at $\frp$ and have a given reduction $\overline x$.

Suppose first that $r=1$. By \eqref{eq:mertens} and \eqref{eq:bad}, at least $N/2$ points are good at some prime $\frp$ in range. Their reductions lie on the fibre of $\Omega_{\OOF}\to\mathcal T$ over $\overline{t_P}$, a curve defined by equations of bounded degree, which has $O(q)$ points over $k(\frp)$, where $q\coloneqq\Norm\frp$. Hence, some class contains $\gg N/q$ points, a number that tends to infinity with $P$, by \eqref{eq:small}, as $q\le P^{\mu}$. Let $\overline\Lambda$ be an affine hyperplane that is transverse at the reduction of this class. By B\'ezout's theorem, a polynomial of degree at most $D_2$ that does not vanish on the curve $Y_P$ has at most $D_1D_2$ zeros on it. Thus, for large $P$, the class spans the monomial space of $Y_P$.

Suppose now that $r\ge2$. Fix $L_0>4h^2$, call a class at a prime $\frp$ in range \emph{heavy} if it has more than $N/(L_0\Norm\frp)$ elements, and let $B_\frp$ be the number of points of $A_P$ in heavy classes at $\frp$. We claim that
\begin{equation}\label{eq:heavy}
 \sum_{\frp\text{ in range}}w_\frp B_\frp=o(N\log P).
\end{equation}
Two of the coordinates $x_1,\,\dots,\,x_s$ are algebraically independent on $Y_P$. Which two may depend on $P$, but the estimates below are uniform, and we may suppose that they are $x_1$ and $x_2$. For an integer $n\ge1$ and $x\in A_P$, let $\rho(x)$ be the vector of the values at $x$ of the $h_n\coloneqq\binom{n+2}2$ monomials of degree at most $n$ in $x_1$ and $x_2$. Draw distinct points $y_1,\,\dots,\,y_{h_n}\in A_P$ uniformly at random, and let $M$ be the matrix with rows $\rho(y_i)$. If $\det M=0$, then some $\rho(y_i)$ lies in the span of the earlier rows, so that $y_i$ is a zero of a nonzero polynomial of degree at most $n$ in $x_1$ and $x_2$ which depends only on $y_1,\,\dots,\,y_{i-1}$. The zeros of such a polynomial on $Y_P$ form a proper closed subset of degree at most $nD_1$. By \eqref{eq:diffuse}, $\det M\ne0$ with probability $1-o(1)$.

For $\frp$ in range, let $c_\frp$ be the number of indices $i$ such that $y_i$ lies in the class at $\frp$ of some $y_j$ with $j<i$, and
\[
 S\coloneqq\sum_{\frp\text{ in range}}c_\frp\log\Norm\frp.
\]
Suppose that $\det M\ne0$. At a finite place, the absolute value of $\det M$ is at most the product over the rows of the largest absolute value of an entry. At $\frp$ in range, this bound improves by the factor $\Norm\frp^{-c_\frp}$. Indeed, the row of a good point has entries in $\OO_\frp$, one of which is $1$, the rows of two points of the same class are congruent modulo $\frp$, and we may subtract from each of the $c_\frp$ rows counted above the row of the first point of its class. At an archimedean place, there is an additional factor $h_n!$ or $(h_n!)^2$. As $h_F(\rho(y))\le nh_F(y)$, the product formula gives
\[
 S\le\sum_{i=1}^{h_n}h_F(\rho(y_i))+[F:\Q]\log(h_n!)\le h_nn\log P+O_n(1).
\]
Without any assumption on $\det M$, the number $c_\frp$ is at most the number of pairs $i<j$ such that $y_i$ and $y_j$ lie in the same class at $\frp$. For each pair, some coordinate of $y_i-y_j$ is a nonzero element of $F$ of logarithmic height $O(\log P)$ that vanishes modulo all these primes, and so the pair contributes $O(\log P)$ to $S$. Thus, $S\ll_n\log P$ in all cases, and
\[
 \mathbb E\,S\le(h_nn+o(1))\log P.
\]

On the other hand, let $\frp$ be in range, $q\coloneqq\Norm\frp$ and $2\le i\le h_n$. The point $y_i$ lies in a heavy class with probability $B_\frp/N$. Given that $y_i$ is a certain point of a heavy class $\mathcal C$, the points $y_1,\,\dots,\,y_{i-1}$ are drawn from the remaining points of $A_P$, and the probability that none of them lies in $\mathcal C$ is at most
\[
 \left(1-\frac{|\mathcal C|-1}{N-1}\right)^{i-1}\le\left(1-\frac1{2L_0q}\right)^{i-1} \le1-\frac{i-1}{4L_0q}
\]
for large $P$, as $N/q\to\infty$ uniformly in $\frp$, by \eqref{eq:small}. Summing over $i$ and $\frp$, we obtain
\[
 \mathbb E\,S\ge\binom{h_n}2\frac1{4L_0N}\sum_{\frp\text{ in range}}w_\frp B_\frp.
\]
Since $4h_nn/\binom{h_n}2=16/(n+3)$, the two bounds for $\mathbb E\,S$ give $\limsup\sum_{\frp\text{ in range}}w_\frp B_\frp/(N\log P)\le16L_0/(n+3)$ for each fixed $n\ge1$, and \eqref{eq:heavy} follows on letting $n\to\infty$.

By \eqref{eq:mertens}, \eqref{eq:bad} and \eqref{eq:heavy}, some prime $\frp$ in range is such that
\[
 A'\coloneqq\{x\in A_P:x\text{ is good at }\frp\text{ and lies in no heavy class}\}
\]
has at least $N/2$ elements. Let $\frp$ be such a prime, and $q\coloneqq\Norm\frp$. We choose an embedding of $F$ in $\C$ and a basis of the monomial space of $Y_P$, which identifies this space over $\C$ with $\C^{h'}$, where $h'\le h$. Take any hyperplane of $\C^{h'}$. Ranks do not change under extension of scalars, and so the vectors $v(x)$ with $x\in A_P$ that lie in this hyperplane span a proper subspace of the monomial space already over $F$. The points $x$ in question therefore lie in a proper closed subset of $Y_P$ of degree at most $D_1D_2$. By \eqref{eq:diffuse}, there are $o(N)$ of them, uniformly in the hyperplane, hence fewer than $|A'|/h'$ once $P$ is large. This guarantees that $\exists g\in\mathrm{GL}_{h'}(\C)$ such that the unit vectors $u_x\coloneqq gv(x)/\lVert gv(x)\rVert$ satisfy
\begin{equation}\label{eq:isotropic}
 \sum_{x\in A'}u_xu_x^*=\frac{|A'|}{h'}\,I.
\end{equation}
Such a $g$ is found by minimising $\Psi(g)\coloneqq\sum_{x\in A'}\log\lVert gv(x)\rVert$ on $\{g:|\det g|=1\}$. To see that the minimum is attained, consider a sequence in this set along which the largest singular value $\varrho$ of $g$ tends to infinity. After passing to a subsequence, the corresponding right singular vectors converge to a unit vector $u$. Then, $\log\lVert gv(x)\rVert\ge\log\varrho-O(1)$ if $v(x)\notin u^\perp$, and $\log\lVert gv(x)\rVert\ge-(h'-1)\log\varrho-O(1)$ in any case, as all singular values of $g$ are at least $\varrho^{-(h'-1)}$. Since fewer than $|A'|/h'$ of the $v(x)$ lie in the hyperplane $u^\perp$, it follows that $\Psi(g)\to\infty$. Hence, $\Psi$ attains its minimum. At a minimiser, the derivative $\operatorname{tr}(X\sum_xu_xu_x^*)$ of $\Psi(\exp(\theta X)g)$ at $\theta=0$ vanishes for all Hermitian $X$ with $\operatorname{tr}X=0$, which gives \eqref{eq:isotropic}.

It remains to choose the hyperplane. Let $\phi$ be an affine linear form on $\A^s$ over $k(\frp)$, chosen uniformly at random, and put $A'_\phi\coloneqq\{x\in A':\phi(\overline x)=0\}$ and $\Sigma\coloneqq\sum_{x\in A'_\phi}u_xu_x^*$. Let $\Sigma'$ be the sum of those terms of $\Sigma$ for which $\phi$ does not vanish identically on the embedded tangent space at $\overline x$ of the fibre through $(\overline{t_P},\overline x)$. A given point of $\A^s(k(\frp))$ is a zero of $\phi$ with probability $1/q$, and so \eqref{eq:isotropic} gives $\mathbb E\,\Sigma=a_0I$ with $a_0\coloneqq|A'|/(qh')$. Moreover, the values of $\phi$ at two distinct points are independent. The contributions to $\Sigma$ of distinct classes are therefore uncorrelated, and that of a class $\mathcal C$ has Frobenius norm at most $|\mathcal C|$. Since $A'$ contains no heavy class,
\[
 \mathbb E\,\lVert\Sigma-a_0I\rVert_{\mathrm F}^2\le\frac1q\sum_{\mathcal C\subset A'} |\mathcal C|^2\le\frac{N^2}{L_0q^2},
\]
the sum being over the classes $\mathcal C\subset A'$ and $\lVert\,\cdot\,\rVert_{\mathrm F}$ the Frobenius norm. The terms of $\Sigma$ that are absent from $\Sigma'$ have operator norm one, and they belong to points $x$ at which $\phi$ satisfies $r+1$ independent linear conditions, so that their expected number is at most $N/q^{r+1}$. As the operator norm does not exceed the Frobenius norm, the Cauchy--Schwarz inequality shows that the operator norm of $\Sigma'-a_0I$ has expectation at most
\[
 \frac N{q\sqrt{L_0}}+\frac N{q^{r+1}}<\frac N{2qh}\le a_0
\]
for large $P$, as $L_0>4h^2$. We fix $\phi$ such that this norm is less than $a_0$. Then, $\Sigma'$ is positive definite. In particular, $\phi$ is not constant, and if $\overline\Lambda$ denotes its zero set, then the vectors $v(x)$, for the points $x\in A'$ at whose reduction $\overline\Lambda$ is transverse, span $\C^{h'}$.
\end{proof}

\section{Heights on a blown-up fibre power}\label{sec:height}

We keep the notation of \S\ref{sec:family}, and complete the proof of Proposition~\ref{prop:witness}. Fix $c\in\Q\cap(a,\lambda)$ and an admissible resolution $R$ of the generic fibre of $\mcY\to T$, with boundary $B$. By \eqref{eq:generic} and Lemma~\ref{lem:threshold} over $K\coloneqq F(T)$, $\exists\ell\in\Z_{\ge1}$ with $\ell c\in\Z$ such that $\ell(K_R+B+cH)$ has a nonzero section $\omega$. In the affine case, let $(\eta,\eta_0)\coloneqq(1,0)$. In the projective case, fix $\eta_0=\eta\in\Q\cap(0,\lambda-c)$.

Let $m\ge2$ be an integer. We shall construct a smooth projective variety $W$ over $F$ and a big line bundle $L$ on $W$, to which \eqref{eq:V} applies with an exceptional set $Z_m$, and, for all large $P$, a point $w\in W(F)\setminus Z_m$ such that
\begin{equation}\label{eq:balance}
 h_{K_W}(w)-\eta h_L(w)\ge\left(m(\lambda-c-\eta_0)-C_0\right)\log P-O_m(1).
\end{equation}
Here and below, $C_0$ and the implied constants in terms $O(\log P)$ do not depend on $m$, whereas those in terms $O_m(1)$ do. By \eqref{eq:V}, the left-hand side of \eqref{eq:balance} is bounded above in terms of $m$. As $\lambda-c-\eta_0>0$, this is a contradiction for $m>C_0/(\lambda-c-\eta_0)$ and $P$ large.

Let $\fib m$ be the closure in $T\times(\PP^s)^m$ of the $m$-fold fibre power of $\mcY$ over $T^\circ$. It is a geometrically integral variety, with points $(t,\xx)$, where $\xx=(x^{(1)},\,\dots,\,x^{(m)})$, and its generic fibre over $T$ is the $m$-fold product of that of $\mcY$. In the affine case, we consider the rational map
\[
 g\colon\fib m\dashrightarrow\PP^{sm},\qquad(t,\xx)\mapsto[1:x^{(1)}:\cdots:x^{(m)}],
\]
written in the affine coordinates of the entries, in which one homogenising coordinate serves all $m$ entries. By Hironaka's theorem \cite{Hi}, there are a smooth projective variety $R_m$ and a birational morphism $R_m\to\fib m$ with the following properties. In the projective case, it is an isomorphism over the smooth locus of $\fib m$, and we put $B_m\coloneqq0$. In the affine case, $g$ extends to a morphism $g\colon R_m\to\PP^{sm}$, the reduced inverse image $B_m$ of the hyperplane at infinity $H_\infty\subset\PP^{sm}$ has simple normal crossings, and $R_m\to\fib m$ is an isomorphism over the open subset of the smooth locus of $\fib m$ on which all entries lie in $\A^s$. Let $f\colon R_m\to T$ be the projection, and $H_i$ the pullback to $R_m$ of the hyperplane class of the $i$-th factor $\PP^s$.

In the affine case, the equations $y_0x^{(i)}_j=x^{(i)}_0y^{(i)}_j$ satisfied on the graph of $g$, where $[y_0:y^{(1)}:\cdots:y^{(m)}]$ are the coordinates of $\PP^{sm}$, show that $B_m$ is the locus where some entry lies at infinity. Let $y\in R_m(F)\setminus B_m$ have integral entries $x^{(i)}$ of height at most $P$. Now, $g^*H_\infty-B_m$ is an effective divisor supported in $B_m$, and so $h_{B_m}(y)\le h_F(g(y))+O_m(1)$. The point $g(y)$ has coordinates in $\OOF$, one of them equal to $1$. Hence,
\[
 H_F(g(y))=\prod_{v\mid\infty}\max_i\max\left(1,\lVert x^{(i)}\rVert_v\right),
\]
where $v$ runs through the archimedean places of $F$ and $\lVert\,\cdot\,\rVert_v$ is the normalised sup norm at $v$. All factors on the right are bounded by $\max_iH_F(x^{(i)})\le P$. This gives, in the affine case and trivially in the projective case,
\begin{equation}\label{eq:bheight}
 h_{B_m}(y)\le[F:\Q]\log P+O_m(1).
\end{equation}
The coefficient of $\log P$ does not depend on $m$, because one homogenising coordinate serves all entries. With a separate coordinate for each entry, it would be $m$.

Next, we show that the generic stalk of the sheaf
\[
 \mathcal F\coloneqq f_*\OO_{R_m}\left(\ell\left(K_{R_m}+B_m+c\sum_{i=1}^mH_i\right)\right)
\]
on $T$ is not zero. Let $R^m$ denote the $m$-fold product of $R$ over $K$, and $\mathrm{pr}_i$ its projections. The divisor $\sum_i\mathrm{pr}_i^*B$ on $R^m$ is reduced and has simple normal crossings, and $\prod_i\mathrm{pr}_i^*\omega$ is a nonzero section of $\ell\left(K_{R^m}+\sum_i\mathrm{pr}_i^*(B+cH)\right)$. The generic fibre $R_{m,K}$ of $f$ is smooth over $K$, by generic smoothness \cite[Cor.~III.10.7]{Har}, and $B_m$ restricts to a divisor with simple normal crossings on it. The $m$-fold product of the generic fibre of $\mcY\to T$ is thus resolved by $R^m$ as well as by $R_{m,K}$, and in the affine case the boundary of each is the reduced inverse image of the locus where an entry lies at infinity. On a third resolution dominating both, on which this inverse image again has simple normal crossings, two applications of Lemma~\ref{lem:pull}(ii) produce a nonzero section of $\ell(K_{R_{m,K}}+B_m+c\sum_iH_i)$. It lies in the generic stalk of $\mathcal F$, as $K_{R_m}$ restricts to $K_{R_{m,K}}$.

We write $A_0$ also for the restriction to $T$ of the hyperplane class of the Pl\"ucker embedding, and $n\coloneqq\dim T$. We claim that
\[
 \ell\left(K_{R_m}+B_m+c\sum_{i=1}^mH_i+(n+1)f^*A_0\right)
\]
has a nonzero section $\omega_m$. This has just been shown if $n=0$. Let $n\ge1$, and let $D'$ be a general member of the base-point-free linear system $|\ell c\sum_iH_i|$ over an algebraic closure of $F$. By Bertini's theorem, $B_m+D'$ has simple normal crossings, so that the pair $(R_m,\Delta)$ with $\Delta\coloneqq B_m+D'/\ell$ is log canonical \cite[Cor.~2.31]{KM}, and $\ell(K_{R_m}+\Delta)\sim\ell(K_{R_m}+B_m+c\sum_iH_i)$. We apply the theorem of Popa and Schnell \cite[Variant~1.6]{PS} to $f$ over the algebraic closure, taking $\ell$ for their integer $k$, $A_0$ for both of their divisors $H$ and $L$ on the base, and the line bundle of $\ell(K_{R_m}+\Delta+f^*A_0)$ for their $B$. Their number $t$ is then $1$, and the theorem asserts that $f_*B\otimes A_0^{\otimes\ell n}\cong\mathcal F\otimes A_0^{\otimes\ell(n+1)}$ is globally generated. Being nonzero, this sheaf has a nonzero global section, also over $F$, which by the projection formula is a section $\omega_m$ as claimed.

Let $y\in R_m(F)$ lie over some $t_P$, outside $B_m$ and the zero divisor of $\omega_m$, with integral entries of height at most $P$. The logarithmic height associated with the divisor of $\omega_m$ is bounded below at $y$ \cite[Thm.~B.3.2(e)]{HS}, and $h_{H_i}(y)\le\log P+O(1)$ $\forall i\le m$. Dividing by $\ell$, and using \eqref{eq:parameter} and \eqref{eq:bheight}, we obtain
\begin{equation}\label{eq:lower}
 h_{K_{R_m}}(y)\ge-mc\log P-O(\log P)-O_m(1).
\end{equation}

We now construct the blow-up. Let $\dPP^s$ be the dual projective space, whose points are the hyperplanes $\Lambda\subset\PP^s$, and $\check H$ its hyperplane class, so that $K_{\dPP^s}=-(s+1)\check H$. The $m$-fold fibre power $\Omega^{[m]}$ of $\Omega$ over $T$ is smooth and irreducible, as $\Omega\to T$ is smooth with irreducible fibres and has its image in the smooth locus of $T$, and we regard it as an open subset of $R_m$. Writing $T_x\Omega_t\subset\PP^s$ for the embedded tangent space at $x$ of the fibre $\Omega_t\subset\A^s$ of $\Omega$ over $t$, let
\begin{align*}
 \mcU&\coloneqq\{(t,\xx,\Lambda)\in\Omega^{[m]}\times\dPP^s: T_{x^{(i)}}\Omega_t\not\subset\Lambda\ \ \forall i\le m\},\\
 \mcC&\coloneqq\{(t,\xx,\Lambda)\in\mcU:x^{(i)}\in\Lambda\ \ \forall i\le m\}.
\end{align*}
At a point of $\mcC$, the differential of the $i$-th condition is nonzero on the tangent space of the $i$-th factor of the fibre of $\Omega^{[m]}$, and it vanishes on those of the other factors. Hence, $\mcC$ is smooth of codimension $m$ in the open subset $\mcU$. Blowing up the closure of $\mcC$ in $R_m\times\dPP^s$, and resolving singularities without changing the blow-up over $\mcU$ \cite{Hi}, we obtain a smooth projective variety $W$ and a projective birational morphism $\pi\colon W\to R_m\times\dPP^s$ such that $\pi^{-1}(\mcU)\to\mcU$ is the blow-up along $\mcC$. Let $E\subset W$ be the closure of its exceptional divisor. As $R_m\times\dPP^s$ is smooth, the relative canonical divisor of $\pi$ is effective, with coefficient $m-1$ along $E$ \cite[Ex.~II.8.5]{Har}. Hence,
\begin{equation}\label{eq:canonical}
 K_W=\pi^*\left(K_{R_m}-(s+1)\check H\right)+(m-1)E+G,
\end{equation}
where $G$ is effective with support disjoint from $\pi^{-1}(\mcU)$.

A congruence gives a lower bound for $h_E$. By spreading out \cite[\S8]{EGA4}, there is a multiple $M_m$ of $M_0$ with the following properties over $\OOF[1/M_m]$. The conditions that define $\mcU$ and $\mcC$ define an open subscheme $\mcU_{\OOF}$ of the product of $\dPP^s$ with the $m$-fold fibre power of $\Omega_{\OOF}$ over $\mathcal T$, and a closed subscheme $\mcC_{\OOF}\subset\mcU_{\OOF}$. The blow-up of $\mcU_{\OOF}$ along $\mcC_{\OOF}$ is an open subscheme of a smooth projective model $\mcW$ of $W$, and its exceptional divisor is the restriction of the closure $\mcE$ of $E$ in $\mcW$. Let $\frp\nmid M_m$ be a prime, and let $(t,\xx,\Lambda)\in\mcU(F)\setminus\mcC$ be such that each $(t,x^{(i)})$ reduces into $\Omega$ modulo $\frp$ and the reduction $\overline\Lambda$ of $\Lambda$ is transverse at each $\overline{x^{(i)}}$. This point extends to an $\OO_\frp$-point of $\mcU_{\OOF}$ whose reduction lies in $\mcC_{\OOF}$. As the blow-up is proper over $\mcU_{\OOF}$, the point $w\in W(F)$ above it extends to an $\OO_\frp$-point of $\mcW$ whose reduction lies on $\mcE$, as in Figure~\ref{fig:blowup}. We compute $h_E$ as a sum of local Weil functions over the places of $F$ \cite[\S8]{Voj}, \cite{Sil87}. At a prime $\mathfrak q\nmid M_m$, we take the valuation at $\mathfrak q$ of a local equation of $\mcE$, evaluated on the $\OO_{\mathfrak q}$-point of $\mcW$ that extends $w$, multiplied by $\log\Norm\mathfrak q$. This function is nonnegative, and it is at least $\log\Norm\frp$ at $\mathfrak q=\frp$. At the remaining places, the Weil functions are bounded below off $E$ \cite[Thm.~8.8]{Voj}. Therefore,
\begin{equation}\label{eq:local}
 h_E(w)\ge\log\Norm\frp-O_m(1).
\end{equation}

We turn to the line bundle $L$. Let $L\coloneqq\pi^*(f^*A_0+g^*H_\infty+\check H)$ in the affine case, and $L\coloneqq\pi^*(f^*A_0+\sum_iH_i+\check H)$ in the projective case. In both cases, $L$ is the pullback of an ample class under a morphism from $W$ to a product of projective spaces which is birational onto its image. Hence, $L$ is big, and \eqref{eq:V} provides a proper closed subset $Z_m\subsetneq W$ such that
\begin{equation}\label{eq:upper}
 h_{K_W}(w)\le\eta h_L(w)+O_m(1)\qquad\forall w\in W(F)\setminus Z_m.
\end{equation}

It remains to find a point to which all these bounds apply. Let $\mcU'\subset\mcU$ be the complement of $\mcC$, of $\pi(Z_m)$ and of the inverse image of the zero divisor of $\omega_m$. It is a nonempty open subset of $\Omega^{[m]}\times\dPP^s$, over which $\pi$ is an isomorphism. In the coordinates $(t,\xx)$ on $\Omega^{[m]}\subset\A^{M+sm}$ and homogeneous coordinates $\Lambda=(\Lambda_0,\,\dots,\,\Lambda_s)$ on $\dPP^s$, we choose $\Phi\in\OOF[t,\xx,\Lambda]$, homogeneous in $\Lambda$, which vanishes on the complement of $\mcU'$ in $\Omega^{[m]}\times\dPP^s$, but not identically on $\Omega^{[m]}\times\dPP^s$. Let $D_2$ be its degree. As $\Omega^{[m]}\times\dPP^s$ is irreducible and dominates $T$, the polynomial $\Phi_P\coloneqq\Phi(t_P,\,\cdot\,,\,\cdot\,)$ does not vanish identically on $\Omega_P^m\times\dPP^s$, for large $P$.

The prime is chosen last. Take $P$ large, and apply Lemma~\ref{lem:selection} with this $D_2$. We get a prime $\frp$ with $P^{\lambda}\le\Norm\frp\le P^{\mu}$, an affine hyperplane $\overline\Lambda$ over $k(\frp)$, and a set $A''\subset A_P\cap\Omega_P$ that spans the monomial space of $Y_P$, such that $\forall x\in A''$ the point $(t_P,x)$ reduces into $\Omega$ modulo $\frp$ and $\overline\Lambda$ is transverse at $\overline x$. Since $\Norm\frp\ge P^{\lambda}$, we also have $\frp\nmid M_m$ when $P$ is large. Write $p$ for the rational prime in $\frp$. In terms of a fixed integral basis of $\OOF$, the coefficients of an equation of $\overline\Lambda$ lift to $\beta_0,\,\dots,\,\beta_s\in\OOF$ with coordinates in $\{0,\,\dots,\,p-1\}$. We put
\[
 \mathcal L\coloneqq\{(\beta_j+pn_j)_{0\le j\le s}:n_j\in\{0,\,\dots,\,D_2\}\ \forall j\}.
\]
The elements of $\mathcal L$ are all congruent modulo $p$, hence modulo $\frp$, and so each of them reduces to this equation of $\overline\Lambda$. Recall that $D_2$ bounds the degree of $\Phi_P$ in each variable $\Lambda_j$, and in each of the $m$ blocks of variables $x^{(i)}$. The grid $\mathcal L$ has $D_2+1$ values in every coordinate, and so no nonzero polynomial of degree at most $D_2$ in each $\Lambda_j$ vanishes on it. Likewise, a polynomial of degree at most $D_2$ in each block that vanishes on $(A'')^m$ vanishes on $\Omega_P^m$: since $A''$ spans the monomial space of $Y_P$, we may replace the entries by arbitrary points of $\Omega_P$, one block after another. It follows that $\Phi_P$ does not vanish identically on $(A'')^m\times\mathcal L$. In other words, $\exists\xx\in(A'')^m$ and a hyperplane $\Lambda\subset\PP^s$ over $F$ with coefficients in $\mathcal L$ such that $(t_P,\xx,\Lambda)\in\mcU'$. This $\Lambda$ reduces to $\overline\Lambda$ modulo $\frp$, and all conjugates of its coefficients are $O_m(p)$, where $p\le\Norm\frp\le P^{\mu}$. Therefore,
\begin{equation}\label{eq:hyperplane}
 h_F(\Lambda)\le[F:\Q]\mu\log P+O_m(1).
\end{equation}

Put $y\coloneqq(t_P,\xx)\in R_m(F)$, and let $w\in W(F)$ be the point lying over $(y,\Lambda)$. Since $(y,\Lambda)\in\mcU'$, the point $w$ lies outside $E$, $\Supp G$ and $Z_m$, and $y$ lies outside $B_m$ and the zero divisor of $\omega_m$. We may thus use \eqref{eq:lower} for $y$ and \eqref{eq:local} for $w$, where $\Norm\frp\ge P^{\lambda}$. As $G$ is effective, we also have $h_G(w)\ge-O_m(1)$. Together with \eqref{eq:canonical} and \eqref{eq:hyperplane}, these bounds give
\[
 h_{K_W}(w)\ge\left((m-1)\lambda-mc\right)\log P-O(\log P)-O_m(1).
\]
On the other hand, by \eqref{eq:parameter}, \eqref{eq:hyperplane} and the bounds for $H_F(g(y))$ and for the heights of the entries, $h_L(w)$ is $O(\log P)+O_m(1)$ in the affine case, and at most $m\log P+O(\log P)+O_m(1)$ in the projective case. This proves \eqref{eq:balance}, which is incompatible with \eqref{eq:upper} for large $m$ and $P$, and so Proposition~\ref{prop:witness} holds. In the affine case, we have used \eqref{eq:V} only for $\eta=1$.\qed

\section{A local obstruction at infinity}\label{sec:local}

We show that a local condition on the boundary of $V$ forces the thresholds of all geometrically integral subvarieties of $V$ over $\Q$ with a smooth rational point to vanish, and deduce Theorem~\ref{thm:box}.

\begin{theorem}\label{thm:local}
Assume \eqref{eq:V} over $\Q$. Let $V\subset\A^s_\Q$ be a closed subset of degree at most $D$, with closure $\overline V\subset\PP^s$, such that the reduced boundary $(\overline V\setminus V)_{\mathrm{red}}$ admits a morphism to $\mcZ_\Q$ for some projective $\Z$-scheme $\mcZ$ and prime $p$ with $\mcZ(\F_p)=\varnothing$. Then, $N_V(P)\ll_{s,D,\eps}P^{\eps}$~$\forall\eps>0$, $P\ge2$, uniformly in $p$ and $\mcZ$.
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{thm:box}, assuming Theorem~\ref{thm:local}]
The level set $V=\{G=n\}$ has degree at most $d$, and its closure lies in the hypersurface $x_0^dG(x/x_0)=nx_0^d$. Its reduced boundary is therefore a closed subscheme of $\mcZ_\Q$, where $\mcZ\subset\PP^{s-1}_\Z$ is defined by $G_d=0$, and $\mcZ(\F_p)=\varnothing$ by hypothesis. Thus, Theorem~\ref{thm:local} gives the assertion for $B\ge2$, and for $1\le B<2$ the box contains at most $3^s$ points of $\Z^s$.
\end{proof}

By Corollary~\ref{cor:excl}, Theorem~\ref{thm:local} reduces to a statement about a single subvariety, which we prove over a finitely generated extension of $\Q$. The field of definition matters here, because the obstruction concerns points over $\F_p$ itself rather than over its finite extensions.

We work over a field $K$ of characteristic zero, with algebraic closure $\Kbar$, and write $Y_{K'}\coloneqq Y\times_KK'$ for a variety $Y$ over $K$ and an extension $K'/K$. Recall from \S\ref{sec:thresholds} that the prime components over $K$ of a divisor with strict normal crossings are smooth. Let $Y$ be a normal variety, and $\Delta$ an effective $\Q$-divisor on $Y$ for which $K_Y+\Delta$ is $\Q$-Cartier. Discrepancies, and klt, plt and lc pairs, are defined as in \cite[Def.~2.34]{KM}. The pair $(Y,\Delta)$ is \emph{geometrically} klt or plt if $(Y_{\Kbar},\Delta_{\Kbar})$ has this property. Our terminology for the minimal model programme (MMP) is that of \cite{KM} and \cite{BCHM}.

\begin{proposition}\label{prop:geom}
Let $K$ be a finitely generated extension of $\Q$, and $Y$ a smooth, projective and geometrically integral variety over $K$ of positive dimension. Let $H$ be an effective big divisor on $Y$ whose linear system is base-point-free, and suppose that $D\coloneqq H_{\mathrm{red}}$ has strict normal crossings. Suppose further that there are a field embedding $K(Y)\hookrightarrow\Q_p$ and a $K$-morphism $D\to\mcZ_K$, where $\mcZ$ is a projective $\Z$-scheme with $\mcZ(\F_p)=\varnothing$. Then, $K_Y+D$ is pseudo-effective.
\end{proposition}

\begin{proof}
Suppose that $K_Y+D$ is not pseudo-effective. We shall produce a smooth, projective and geometrically rationally connected variety over a subfield of $\Q_p$, with a morphism to $\mcZ$, and reduce it modulo $p$.

Since $K$ is infinite, we may choose a member $H'\in|H|$ defined over $K$ which is general in the sense of Bertini's theorem \cite[Cor.~III.10.9]{Har}, applied on $Y_{\Kbar}$ and on each stratum of $D_{\Kbar}$. Thus, $H'$ is smooth, it has no component in common with $D$, and $D+H'$ has strict normal crossings. Fix $u\in\Q\cap(0,1)$ with $uH\le D$, and put $\Delta\coloneqq D-uH+uH'$. Then, $\Delta$ is effective and $\Delta\qsim D$. Moreover, $\Delta$ is big, since $uH'$ is big and $D-uH\ge0$, and its coefficients lie in $[0,1)$, so that $(Y,\Delta)$ is geometrically klt, by \cite[Cor.~2.31]{KM}. Finally, $K_Y+\Delta\qsim K_Y+D$ is not pseudo-effective.

Under these conditions, a $(K_Y+\Delta)$-MMP over $K$ with scaling of an ample divisor terminates with a Mori fibre space \cite[Lem.~21.3, Thm.~21.7 and Cor.~21.9]{LM}. Over $\C$, this is \cite[Cor.~1.3.2]{BCHM}. It consists of birational maps over $K$ and a morphism $g$,
\[
 Y=M_0\dashrightarrow M_1\dashrightarrow\cdots\dashrightarrow M\xrightarrow{\ g\ }S,
\]
in which every $M_i$ is a projective variety that is $\Q$-factorial over $K$, the $i$-th map is the divisorial contraction or the flip associated with an extremal contraction $\psi_i\colon M_i\to M_i'$, and $g_*\OO_M=\OO_S$ with $\dim S<\dim M$. Subscripts $i$ and $M$ denote strict transforms on $M_i$ and $M$ of divisors on $Y$. The divisor $-(K_{M_i}+\Delta_i)$ is ample over $M_i'$, the divisor $K_{M_{i+1}}+\Delta_{i+1}$ is ample over $M_i'$ if $\psi_i$ is small, and $-(K_M+\Delta_M)$ is $g$-ample. Since $\Delta\qsim D$, the same holds with $D$ in place of $\Delta$.

No divisor is extracted by the map $Y\dashrightarrow M$. Pushing forward therefore defines injections $H^0(Y,\OO_Y(jD))\hookrightarrow H^0(M,\OO_M(jD_M))$ $\forall j\ge1$, and as $D$ is big, so is $D_M$. The generic fibre of $g$ has positive dimension, and the restriction of $D_M$ to it is again big, hence nonzero. Some prime component $E_M$ of $D_M$ over $K$ must therefore dominate $S$. Its strict transform $E$ on $Y$ is a prime component of $D$ over $K$, and it is smooth, because $D$ has strict normal crossings.

Let $v\in\Q\cap(0,1)$, and put $\Gamma\coloneqq E+(1-v)(D-E)$. Since $E$ is smooth, the components of $E_{\Kbar}$ are pairwise disjoint, and every other component of $D$ has coefficient $1-v$ in $\Gamma$. By \cite[Cor.~2.31]{KM}, the pair $(Y,\Gamma)$ is geometrically plt. We have $K_Y+\Gamma=K_Y+D-v(D-E)$, the divisors $D_i-E_i$ are $\Q$-Cartier, and relative ampleness is an open condition. The MMP has finitely many steps. We may therefore take $v$ so small that the three ampleness statements above hold with $\Gamma$ in place of $\Delta$, and they remain true over $\Kbar$. Along $Y_{\Kbar}\dashrightarrow M_{\Kbar}$, discrepancies with respect to $\Gamma$ can only go up \cite[Lem.~3.38]{KM}. As $(Y,\Gamma)$ is geometrically plt, a divisor whose discrepancy with respect to $(M_{\Kbar},\Gamma_M)$ is $-1$ must therefore be a component of $E_{\Kbar}$. Now, $E$ is a prime divisor over $K$, and so $\Gal(\Kbar/K)$ permutes these components transitively. If one of them were contracted, then all of them would be, which is not the case, as $E_M\ne0$. Each of them therefore survives on $M_{\Kbar}$, which makes $(M,\Gamma_M)$ geometrically plt.

Denote by $\eta$ the generic point of $S$, and put $K_S\coloneqq K(S)$. The restriction of $\Gamma_M$ to the generic fibre $M_\eta$ of $g$ splits as
\[
 \Gamma_M|_{M_\eta}=G+C,\qquad G\coloneqq E_M|_{M_\eta},\qquad C\coloneqq(1-v)(D_M-E_M)|_{M_\eta}.
\]
Here, $G$ is reduced, and $G\ne0$ because $E_M$ dominates $S$. The coefficients of $C$ are all less than one. Every local ring of $M_\eta$ is a local ring of $M$, so that $M_\eta$ is normal. From $g_*\OO_M=\OO_S$ we get $H^0(M_\eta,\OO_{M_\eta})=K_S$, and so $M_\eta$ is geometrically connected. In characteristic zero, a normal variety is geometrically normal. Therefore, $M_\eta$ is geometrically integral. Restricting a log resolution of $(M,\Gamma_M)$ to the generic fibre shows that $(M_\eta,G+C)$ is geometrically plt, and $-(K_{M_\eta}+G+C)$ is ample because $-(K_M+\Gamma_M)$ is $g$-ample.

Over $\overline{K_S}$, the non-klt locus of $(M_\eta,G+C)$ is the support of $G$, as the pair is plt and $\lfloor G+C\rfloor=G$. Since $-(K_{M_\eta}+G+C)$ is ample, the connectedness theorem of Shokurov and Koll\'ar \cite[Thm.~17.4]{Kol92} shows that $G_{\overline{K_S}}$ is connected, and $G_{\overline{K_S}}$ is normal by \cite[Prop.~5.51]{KM}. A connected normal scheme is integral, and therefore $G$ is geometrically integral. If $\dim G=0$, then $G=\Spec K_S$. If $\dim G>0$, then adjunction \cite[Def.~4.2 and Lem.~4.8]{Kol13} provides an effective $\Q$-divisor $\Theta$ on $G$, the different, such that $(K_{M_\eta}+G+C)|_G\qsim K_G+\Theta$ and $(G,\Theta)$ is geometrically klt. As $-(K_G+\Theta)$ is ample, $G_{\overline{K_S}}$ is rationally connected, by \cite[Thm.~1]{Zh06} (see also \cite[Cor.~1.13]{HM}).

Since $E_M$ is birational to $E$, and $G$ contains the generic point of $E_M$, the morphism $E\to\mcZ_K$ induces a rational map $G\dashrightarrow\mcZ_{K_S}$ over $K_S$. Resolving the singularities of $G$ and the indeterminacy of this map \cite{Hi}, we obtain a smooth, projective and geometrically integral variety $G'$ over $K_S$, birational to $G$, with a morphism $G'\to\mcZ_{K_S}$. If $\dim G'>0$, then $G'$ is geometrically rationally connected, since rational connectedness is a birational invariant of proper varieties \cite[Prop.~IV.3.3]{Kol96}.

Now, $K_S\subset K(M)=K(Y)$, and we fix the embedding $K_S\hookrightarrow\Q_p$ obtained by restriction. Put $G'_{\Q_p}\coloneqq G'\times_{K_S}\Q_p$, choose a closed embedding $G'_{\Q_p}\subset\PP^N_{\Q_p}$, and let $\mathcal G$ be the scheme-theoretic closure of the graph of $G'_{\Q_p}\to\mcZ_{\Q_p}$ in $\PP^N_{\Z_p}\times_{\Z_p}\mcZ_{\Z_p}$. Then, $\mathcal G$ is projective and flat over $\Z_p$, being torsion-free over a discrete valuation ring, and its generic fibre is $G'_{\Q_p}$, so that $\mathcal G$ is a model of $G'_{\Q_p}$ in the sense of \cite{Es07}. We claim that the special fibre of $\mathcal G$ has an $\F_p$-point. If $\dim G'=0$, then $G'=\Spec K_S$, so $G'_{\Q_p}$ is a $\Q_p$-point of $\mathcal G$, which extends to a $\Z_p$-point by properness. Let $\dim G'>0$. Rational connectedness is preserved by extension of algebraically closed fields \cite[Def.~IV.3.2]{Kol96}. Over any algebraically closed field containing $\Q_p$, two points of $G'$ therefore lie on a rational curve \cite[Thm.~IV.3.9]{Kol96}, and the degree map on the Chow group of zero-cycles is an isomorphism. By the decomposition of the diagonal of Bloch and Srinivas \cite[Prop.~1]{BS}, as in the proof of \cite[Cor.~1.2]{Es06}, it follows that $H^i(G'_{\overline{\Q_p}},\Q_{\ell'})$ is supported in codimension at least one $\forall i\ge1$ and primes $\ell'\ne p$. Esnault's theorem \cite[Cor.~1.2]{Es07} now shows that the special fibre of $\mathcal G$ has an $\F_p$-point. In either case, projecting to $\mcZ$ gives a point of $\mcZ(\F_p)$, which contradicts the hypothesis.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:local}]
By Corollary~\ref{cor:excl}, applied with $A=V(\Q)\cap\Z^s$ and $b=0$, it suffices to show that $\alog(Y)=0$ for every geometrically integral closed subvariety $Y\subset V$ over $\Q$ of positive dimension that has a smooth rational point $y_0$. Hironaka's theorem \cite{Hi} over $\Q$ provides a projective resolution of singularities $R\to\overline Y$, an isomorphism near $y_0$, on which the reduced inverse image $D$ of the hyperplane at infinity has strict normal crossings. The full inverse image $H$ of this hyperplane satisfies $H_{\mathrm{red}}=D$, it is big and $|H|$ is base-point-free, as $R\to\overline Y\subset\PP^s$ is birational onto its image. Being reduced, $D$ maps to $\overline V$ through the reduced boundary of $V$, and hence to $\mcZ_\Q$.

It remains to embed $\Q(R)$ in $\Q_p$. Let $n\coloneqq\dim R$, and let $\varphi\colon U\to\A^n_\Q$ be an \'etale morphism on an open neighbourhood $U$ of $y_0$. By the $p$-adic inverse function theorem \cite[Part~II]{Se}, the image of $U(\Q_p)$ under $\varphi$ contains a product of balls $\mathcal B_1\times\dots\times\mathcal B_n\subset\Q_p^n$. The elements of $\Q_p$ that are algebraic over a given countable subfield form a countable set, and so we may choose $u_j\in\mathcal B_j$ transcendental over $\Q(u_1,\,\dots,\,u_{j-1})$, for $j=1,\,\dots,\,n$ in turn. A point $y\in U(\Q_p)$ with $\varphi(y)=(u_1,\,\dots,\,u_n)$ lies over the generic point of $\A^n_\Q$, and hence over that of $R$, as $\varphi$ is quasi-finite. Thus, $y$ defines an embedding $\Q(R)\hookrightarrow\Q_p$. By Proposition~\ref{prop:geom}, $K_R+D$ is pseudo-effective, and so $\alog(Y)=0$.
\end{proof}

The restriction to subvarieties with a smooth rational point is essential. For instance, let $V\subset\A^3_\Q$ be the cone $x^4+y^4+z^4=0$. Its boundary is the plane quartic $C$ with the same equation, and the subscheme of $\PP^2_\Z$ defined by this equation has no point over $\F_5$. Thus, $V$ satisfies the hypothesis of Theorem~\ref{thm:local} with $p=5$. The only rational point of $V$ is the vertex, which is singular. Blowing up the vertex of $\overline V$, we obtain a ruled surface $\pi\colon R\to C$ on which the boundary $B$ is a section. On a ruling, $K_R+B$ has degree $-1$ and $H$ has degree $1$, whence $\alog(V)\ge1$. In fact, $\alog(V)=1$, as $K_R+B+H\sim\pi^*(K_C+\OO_C(1))$ is effective.

The hypothesis of Theorem~\ref{thm:local} holds for the level sets of $x_1^k+\dots+x_k^k$, whose reduced boundary is the hypersurface $x_1^k+\dots+x_k^k=0$ in $\PP^{k-1}$, precisely when $k+1$ is prime.

\begin{proposition}\label{prop:localexact}
Let $k\ge2$, and let $X_k\subset\PP^{k-1}_\Q$ be the hypersurface $x_1^k+\dots+x_k^k=0$. There are a prime $p$, a projective $\Z$-scheme $\mcZ$ with $\mcZ(\F_p)=\varnothing$ and a morphism $X_k\to\mcZ_\Q$ if and only if $k+1$ is prime.
\end{proposition}

\begin{proof}
If $p=k+1$ is prime, then we may take for $\mcZ$ the subscheme of $\PP^{k-1}_\Z$ defined by the same equation, as in the proof of Theorem~\ref{thm:main}. Conversely, suppose that $p$, $\mcZ$ and a morphism $X_k\to\mcZ_\Q$ are given, and let $E$ be either $\Q_p$ or a finite totally ramified extension of $\Q_p$. If $X_k$ had a point over $E$, then its image in $\mcZ(E)$ would extend to a point of $\mcZ$ over the ring of integers of $E$, by properness, and the reduction of this point would lie in $\mcZ(\F_p)$. We show that, if $k+1$ is composite, then $X_k$ has such a point for every prime $p$.

Let $H\coloneqq(\F_p^\times)^k$, and for $z\in\F_p^\times$ let $\ell(z)$ be the least number of elements of $H$ with sum $z$, which depends only on the coset $zH$. Consider a relation $h_1+\dots+h_m=0$ with $h_i\in H$ of least length $m$. Then, $m\le p$, as the sum of $p$ copies of $1$ vanishes. For $1\le b<m$, the sum $z$ of any $b$ terms of the relation is nonzero and satisfies $\ell(z)=b$, since these terms could otherwise be replaced by fewer elements of $H$. Thus, $\ell$ takes the values $1,\,\dots,\,m-1$, and so $m-1\le[\F_p^\times:H]\le k$. Suppose that $m=k+1$. Then, $\ell$ takes distinct values on distinct cosets, and the sum of any $b$ terms of the relation lies in the coset $C_b$ on which $\ell=b$. If $k+1=ab$ with $a,b>1$, we divide the relation into $a$ blocks of $b$ terms. The sums of the blocks lie in $C_b$, and on dividing them by an element of $C_b$ we obtain a relation of length $a<m$ between elements of $H$. Thus, $m\le k$ if $k+1$ is composite.

Let $k+1$ be composite. If $p\nmid k$, then $k$-th roots of $h_1,\,\dots,\,h_m$, followed by $k-m$ zeros, are the coordinates of a point over $\F_p$ of the hypersurface in $\PP^{k-1}_\Z$ defined by the equation of $X_k$. One of the partial derivatives of the equation does not vanish there, and so the point lifts to $X_k(\Q_p)$, by Hensel's lemma. If $p\mid k$, write $k=p^ad$ with $p\nmid d$, and let $u\in1+p\Z_p$ satisfy $u^d=1-p$, which is possible by Hensel's lemma again. Then, $u-1$ has valuation one, so that $(1+T)^{p^a}-u$ is an Eisenstein polynomial in $T$. If $T$ is one of its roots, then the point with $p-1$ entries equal to $1$, one entry equal to $1+T$ and $k-p$ zeros lies on $X_k$, and it is defined over the totally ramified extension $\Q_p(T)$ of $\Q_p$.
\end{proof}

For the other exponents, Corollary~\ref{cor:excl} still bounds $R_k(n)$ in terms of the thresholds of the subvarieties of the level sets, but these need not vanish. For $k=3$, Mahler's example \cite{Ma} rests on the identity
\[
 (9t^4)^3+(3t-9t^4)^3+(1-9t^3)^3=1,
\]
which defines a polynomial curve on the surface $x^3+y^3+z^3=1$. The first two entries have sum $3t$. Hence, the parametrisation is birational, and the curve has degree four. Taking $t=j/q$ with integers $1\le j\le q/3$, and multiplying the three entries by $q^4$, we obtain $\gg q$ representations of $q^{12}$ as a sum of three positive cubes. By Lemma~\ref{lem:curves}, the curve and its dilates have threshold $1/4$, in accordance with the resulting lower bound $R_3(N^3)\gg N^{1/4}$ for $N=q^4$.

\section{Rational points of bounded height}\label{sec:manin}

Let $F$ again be a number field. For a projective variety $Y$ over a field of characteristic zero, a $\Q$-Cartier divisor $L$ on $Y$ and a resolution of singularities $\widetilde Y\to Y$, we put $a(Y,L)\coloneqq\inf\{t\in\R:K_{\widetilde Y}+tL\text{ is pseudo-effective}\}$ if the pullback of $L$ to $\widetilde Y$ is big, and $a(Y,L)\coloneqq+\infty$ otherwise, as in \cite[Def.~3.1]{LT}. This does not depend on the resolution, and for a subvariety $Y$ of $\PP^N$ of positive dimension, with hyperplane class $H$, the threshold of \S\ref{sec:thresholds} in the projective case is $\max(0,a(Y,H))$. We extend the projective case of Corollary~\ref{cor:excl} to any ample polarisation.

\begin{corollary}\label{cor:project}
Assume \eqref{eq:V} over $F$. Let $X$ be a projective variety over $F$, $A$ an ample $\Q$-Cartier divisor on $X$ with a height $H_{A,F}$ attached to it, and $U\subset X$ an open subset. Let $b\ge0$ be such that $a(Y,A)\le b$ for every geometrically integral closed subvariety $Y\subset X$ over $F$ of positive dimension that meets $U$. Then,
\[
 \#\{x\in U(F):H_{A,F}(x)\le T\}\ll_{\eps}T^{b+\eps}\qquad\forall\eps>0,\ T\ge2,
\]
where the implied constant may also depend on $X$, on $A$ and on the height, but not on $U$.
\end{corollary}

\begin{proof}
We embed $X$ in a projective space by a very ample Cartier multiple $H=mA$. For the subvarieties $Y$ in question, $a(Y,H)=a(Y,A)/m\le b/m$. Moreover, $a(Y,H)\le\dim X+1$, by Lemma~\ref{lem:threshold}, so that we may suppose that $b\le m(\dim X+1)$. As $H_F\asymp H_{A,F}^m$ on $X(F)$, the assertion now follows from the projective case of Corollary~\ref{cor:excl}, which is part of Theorem~\ref{thm:general}, applied to $U(F)$ with $b/m$ and $\eps/m$ in place of $b$ and $\eps$. The implied constant does not depend on $b$, because $b$ is bounded.
\end{proof}

If $F=\Q$, if $X\subset\PP^N$ is geometrically integral with hyperplane class $A$, and if $b\ge1$, then a bound of this kind, in which the hypothesis is imposed on all integral subvarieties of the base change of $X$ to $\overline\Q$ that meet $U$, follows already from the weak Bombieri--Lang conjecture \cite[Thm.~1.6]{CD}. Exponents below one are needed here, as the Fujita invariants with respect to the very ample class $mA$ are those with respect to $A$ divided by $m$.

\begin{proof}[Proof of Theorem~\ref{thm:manin}]
Let $a\coloneqq a(X,L)$, which is positive, as $X$ is geometrically uniruled \cite{BDPP}. By \cite[Thm.~3.3]{LT}, the subvarieties $Y$ of the base change of $X$ to an algebraic closure of $F$ with $a(Y,L)>a$ are contained in a proper closed subset $X'$. As the set of these subvarieties is stable under the Galois group, we may take $X'$ to be defined over $F$. Since $L$ is big, we may write $L\qsim A+E$ over $F$, with $A$ ample and $E$ effective. Let
\[
 U\coloneqq X\setminus(X'\cup\Supp E),
\]
and let $Y\subset X$ be a geometrically integral closed subvariety of positive dimension that meets $U$. Then, the restriction of $L$ to $Y$ is big, and $a(Y,L)\le a$. Let $\delta\in\Q_{>0}$. The divisor $L+\delta A$ is ample, as $L$ is nef. On a resolution of singularities $\widetilde Y$ of $Y$, the class $K_{\widetilde Y}+aL$ is pseudo-effective, as $a\ge a(Y,L)$ and $L$ is nef, and it remains so on adding $a\delta A$, whence $a(Y,L+\delta A)\le a$. Now compare heights. As $L-A\qsim E$ is effective and $U$ avoids its support, we have $h_A\le h_L+O(1)$ on $U(F)$, and so $H_{L+\delta A,F}\ll_\delta H_{L,F}^{1+\delta}$ there. Next, we invoke Corollary~\ref{cor:project} for the ample divisor $L+\delta A$, taking $b=a$ and $\delta$ for $\eps$. It yields $\#\{x\in U(F):H_{L,F}(x)\le T\}\ll_{\delta}T^{(1+\delta)(a+\delta)}$. Taking $\delta$ so small that $(1+\delta)(a+\delta)\le a+\eps$ completes the proof, since $\eps$ played no part in the definition of $U$.
\end{proof}

For del Pezzo surfaces, we can say exactly which curves have to be removed.

\begin{corollary}\label{cor:dp}
Assume \eqref{eq:V} over $\Q$. Let $X$ be a smooth and geometrically integral del Pezzo surface over $\Q$, and let $U\subset X$ be what remains when all geometric rational curves of anticanonical degree one are removed. Then, $\#\{x\in U(\Q):H_{-K_X}(x)\le P\}\ll_{X,\eps}P^{1+\eps}$ $\forall\eps>0$, $P\ge2$.
\end{corollary}

\begin{proof}
We apply Corollary~\ref{cor:project} with $A=-K_X$ and $b=a(X,A)=1$. On the normalisation of a curve of geometric genus $g$ and anticanonical degree $e$, the divisor $K+tA$ has degree $2g-2+te$, so that the Fujita invariant of the curve is $(2-2g)/e$. This exceeds one only for the rational curves of anticanonical degree one, of which there are finitely many, by \cite[Thm.~3.3]{LT}. Hence, $U$ is open, and the hypothesis of Corollary~\ref{cor:project} is satisfied.
\end{proof}

If $K_X^2\ge2$, then $U$ is the complement of the $(-1)$-curves of $X$. Indeed, a curve $C$ of anticanonical degree one has $C^2\le1/K_X^2$, by the Hodge index theorem, and $2p_a(C)-2=C^2-1$, by adjunction, whence $C^2=-1$ and $p_a(C)=0$. If $K_X^2=1$, then $U$ also excludes the singular rational members of $|-K_X|$.

As an example, we consider square values of ternary quartic forms. For a form $G\in\Z[x_0,x_1,x_2]$ of degree four which defines a smooth plane curve, let
\[
 N_G(B)\coloneqq\#\{(x,t)\in\Z^3\times\Z:\norm{x}\le B,\ t^2=G(x)\}.
\]
A problem of Browning \cite[p.~53, problem~(v)]{BrownDP} concerns the form $x_0^4+x_1^4+x_2^4$.

\begin{theorem}\label{thm:squares}
Assume \eqref{eq:V} over $\Q$. Let $\mathcal L_G$ be the set of lines $\ell\subset\PP^2$ defined over $\Q$ on which $G$ restricts to the square of a binary quadratic form over $\Q$, and for $\ell\in\mathcal L_G$ let $V_\ell\subset\R^3$ and $\Lambda_\ell\coloneqq V_\ell\cap\Z^3$ be the corresponding plane and its lattice of integral points. Then,
\begin{equation}\label{eq:squares}
 N_G(B)=2B^2\sum_{\ell\in\mathcal L_G} \frac{\operatorname{area}(V_\ell\cap[-1,1]^3)}{\operatorname{covol}(\Lambda_\ell)} +O_{G,\eps}(B^{1+\eps})\qquad\forall\eps>0.
\end{equation}
If $G=x_0^4+x_1^4+x_2^4$, then $\mathcal L_G=\varnothing$ and $N_G(B)\ll_\eps B^{1+\eps}$, where the exponent is best possible.
\end{theorem}

\begin{proof}
The equation $t^2=G(x)$ defines a surface $X_G$ in the weighted projective space $\PP(1,1,1,2)$. As the quartic $G=0$ is smooth, $X_G$ is a smooth del Pezzo surface of degree two, whose anticanonical map $\pi$ is the double cover $(x,t)\mapsto x$ of $\PP^2$. In particular, $H_\Q\circ\pi$ is a height for $L=-K_{X_G}$, and we use it as $H_L$.

Consider a geometric curve $C\subset X_G$ of anticanonical degree one. Then, $\pi$ maps $C$ birationally onto a line $\ell$, and $\pi^{-1}(\ell)$ is the union of $C$ and one further curve of anticanonical degree one. It follows that the restriction of $G$ to $\ell$ is the square of a binary quadratic form $Q_\ell$, the two curves being $t=\pm Q_\ell(x)$. When $C$ is defined over $\Q$, so are $\ell$ and $Q_\ell$, which means that $\ell\in\mathcal L_G$. Conversely, over each $\ell\in\mathcal L_G$ there are two such curves defined over $\Q$. A curve $C$ that is not defined over $\Q$ has only finitely many rational points, which lie on its conjugates.

Let $(x,t)$ be a solution with $x\ne0$, and write $x=gx'$ with $g\ge1$ and $x'$ primitive. Then, $t=g^2t'$ with $t'\in\Z$, and $(x',t')$ defines a rational point of $X_G$ of height at most $B/g$, which in turn determines $(x',t')$ up to the sign of $x'$. By Corollary~\ref{cor:dp} and the preceding paragraph, the number of solutions with $x\notin\bigcup_\ell V_\ell$ is therefore
\[
 \ll_{G,\eps}1+\sum_{1\le g\le B}(B/g)^{1+\eps}\ll_{G,\eps}B^{1+\eps}.
\]
For $x\in\Lambda_\ell$, the number $Q_\ell(x)$ is rational with an integral square, hence an integer, and so $x$ gives two solutions unless $Q_\ell(x)=0$. The latter holds for $O_G(B)$ points of the box, two distinct planes share $O(B)$ points of the box, and $\#\{x\in\Lambda_\ell:\norm{x}\le B\}= B^2\operatorname{area}(V_\ell\cap[-1,1]^3)/\operatorname{covol}(\Lambda_\ell)+O_G(B)$. This proves \eqref{eq:squares}.

Finally, let $G=x_0^4+x_1^4+x_2^4$, and suppose that there is a line $\ell\in\mathcal L_G$. The lattice $\Lambda_\ell$ is saturated of rank two, and so its reduction modulo two is a plane in $\F_2^3$. This plane has a nonzero vector in common with the plane $x_0+x_1+x_2=0$. In other words, some $x\in\Lambda_\ell$ has exactly two odd coordinates. Then, $G(x)\equiv2\bmod4$, which is impossible, as $G(x)=Q_\ell(x)^2$ is the square of an integer. Therefore, $\mathcal L_G$ is empty. As for the exponent, $x=(j,0,0)$ and $t=\pm j^2$ with $0<|j|\le B$ already give $\gg B$ solutions, and so it cannot be less than one.
\end{proof}

The form $x_0^4+x_1^4-x_2^4$ equals $x_0^4$ on the line $x_1=x_2$, which gives a term of order $B^2$ in \eqref{eq:squares}.

\medskip
\noindent\textbf{Acknowledgements.} We thank Thomas Bloom for providing comments to the second author.

\medskip
\noindent\textbf{AI Disclosure.} This work is entirely due to GPT-6.3~Astra, with subsequent human-guided editing with Claude Fable~5.2. The authors claim no credit for any of the contents of this paper, but do claim responsibility for its correctness.


\begin{thebibliography}{EGA\,IV$_3$}

\bibitem[BCHM10]{BCHM}
C.~Birkar, P.~Cascini, C.~D.~Hacon and J.~McKernan, \href{https://arxiv.org/abs/math/0610203}{\emph{Existence of minimal models for varieties of log general type}}, J.~Amer. Math. Soc. \textbf{23} (2010), 405--468.

\bibitem[BDPP13]{BDPP}
S.~Boucksom, J.-P.~Demailly, M.~P\u{a}un and T.~Peternell, \href{https://arxiv.org/abs/math/0405285}{\emph{The pseudo-effective cone of a compact K\"ahler manifold and varieties of negative Kodaira dimension}}, J.~Algebraic Geom. \textbf{22} (2013), 201--248.

\bibitem[Bou16]{Bou}
J.~Bourgain, \emph{On the Vinogradov mean value}, \href{https://arxiv.org/abs/1601.08173}{arXiv:1601.08173} (2016).

\bibitem[BP89]{BP}
E.~Bombieri and J.~Pila, \href{https://doi.org/10.1215/S0012-7094-89-05915-2}{\emph{The number of integral points on arcs and ovals}}, Duke Math.~J. \textbf{59} (1989), 337--357.

\bibitem[Br07]{BrownDP}
T.~D.~Browning, \href{https://cims.nyu.edu/~tschinke/books/gauss-dirichlet/browning.pdf}{\emph{An overview of Manin's conjecture for del Pezzo surfaces}}, in \emph{Analytic number theory}, Clay Math. Proc. \textbf{7}, Amer. Math. Soc., Providence, RI, 2007, 39--55.

\bibitem[BS83]{BS}
S.~Bloch and V.~Srinivas, \href{https://doi.org/10.2307/2374341}{\emph{Remarks on correspondences and algebraic cycles}}, Amer. J.~Math. \textbf{105} (1983), 1235--1253.

\bibitem[CD26]{CD}
S.~Chow and R.~Dietmann, \href{https://hexagonmath.org/pdf/2612.01280v1}{\emph{Birch's theorem in fewer variables}}, preprint, hexagon:2612.01280v1 (2026).

\bibitem[DW26]{DW1}
M.~Davidson and T.~D.~Wooley, \href{https://hexagonmath.org/pdf/2612.01182v1}{\emph{Bombieri--Lang, Hypothesis~$K^*$, and Waring's problem}}, preprint, hexagon:2612.01182v1 (2026).

\bibitem[EGA\,IV$_3$]{EGA4}
A.~Grothendieck, \emph{\'El\'ements de g\'eom\'etrie alg\'ebrique.~IV. \'Etude locale des sch\'emas et des morphismes de sch\'emas.~III}, Inst. Hautes \'Etudes Sci. Publ. Math. \textbf{28} (1966).

\bibitem[EP]{EP}
T.~F.~Bloom, \emph{Erd\H{o}s problems}, \href{https://www.erdosproblems.com/322}{Problem~322}, accessed December 2026.

\bibitem[Er36]{Er}
P.~Erd\H{o}s, \emph{On the representation of an integer as the sum of $k$ $k$-th powers}, J.~London Math. Soc. \textbf{11} (1936), 133--136.

\bibitem[Es06]{Es06}
H.~Esnault, \href{https://doi.org/10.4007/annals.2006.164.715}{\emph{Deligne's integrality theorem in unequal characteristic and rational points over finite fields}}, Ann. of Math.~(2) \textbf{164} (2006), 715--730.

\bibitem[Es07]{Es07}
H.~Esnault, \href{https://doi.org/10.1016/j.crma.2007.05.017}{\emph{Coniveau over $p$-adic fields and points over finite fields}}, C.~R. Math. Acad. Sci. Paris \textbf{345} (2007), 73--76.

\bibitem[EV05]{EV}
J.~Ellenberg and A.~Venkatesh, \href{https://doi.org/10.1155/IMRN.2005.2163}{\emph{On uniform bounds for rational points on nonrational curves}}, Int. Math. Res. Not. \textbf{2005}, no.~35, 2163--2181.

\bibitem[Har77]{Har}
R.~Hartshorne, \emph{Algebraic geometry}, Graduate Texts in Mathematics \textbf{52}, Springer, New York, 1977.

\bibitem[HB02]{HB}
D.~R.~Heath-Brown, \href{https://doi.org/10.2307/3062125}{\emph{The density of rational points on curves and surfaces}}, with an appendix by J.-L.~Colliot-Th\'el\`ene, Ann. of Math.~(2) \textbf{155} (2002), 553--598.

\bibitem[Hi64]{Hi}
H.~Hironaka, \emph{Resolution of singularities of an algebraic variety over a field of characteristic zero.~I, II}, Ann. of Math.~(2) \textbf{79} (1964), 109--203; 205--326.

\bibitem[HL25]{HL}
G.~H.~Hardy and J.~E.~Littlewood, \emph{Some problems of `Partitio Numerorum'~(VI): Further researches in Waring's problem}, Math.~Z. \textbf{23} (1925), 1--37.

\bibitem[HM07]{HM}
C.~D.~Hacon and J.~McKernan, \href{https://arxiv.org/abs/math/0504330}{\emph{On Shokurov's rational connectedness conjecture}}, Duke Math.~J. \textbf{138} (2007), 119--136.

\bibitem[HMX13]{HMX}
C.~D.~Hacon, J.~McKernan and C.~Xu, \href{https://doi.org/10.4007/annals.2013.177.3.6}{\emph{On the birational automorphisms of varieties of general type}}, Ann. of Math.~(2) \textbf{177} (2013), 1077--1111.

\bibitem[HS00]{HS}
M.~Hindry and J.~H.~Silverman, \emph{Diophantine geometry: an introduction}, Graduate Texts in Mathematics \textbf{201}, Springer, New York, 2000.

\bibitem[KM98]{KM}
J.~Koll\'ar and S.~Mori, \href{https://doi.org/10.1017/CBO9780511662560}{\emph{Birational geometry of algebraic varieties}}, Cambridge Tracts in Mathematics \textbf{134}, Cambridge University Press, 1998.

\bibitem[Kol92]{Kol92}
J.~Koll\'ar et al., \emph{Flips and abundance for algebraic threefolds}, Ast\'erisque \textbf{211}, Soci\'et\'e Math\'ematique de France, Paris, 1992.

\bibitem[Kol96]{Kol96}
J.~Koll\'ar, \emph{Rational curves on algebraic varieties}, Ergebnisse der Mathematik und ihrer Grenzgebiete~(3) \textbf{32}, Springer, Berlin, 1996.

\bibitem[Kol13]{Kol13}
J.~Koll\'ar, \emph{Singularities of the minimal model program}, with the collaboration of S.~Kov\'acs, Cambridge Tracts in Mathematics \textbf{200}, Cambridge University Press, 2013.

\bibitem[LM26]{LM}
S.~Lyu and T.~Murayama, \emph{The relative minimal model program for excellent algebraic spaces and analytic spaces in equal characteristic zero}, \href{https://arxiv.org/abs/2209.08732v4}{arXiv:2209.08732v4} (2026).

\bibitem[LT19]{LT}
B.~Lehmann and S.~Tanimoto, \href{https://arxiv.org/abs/1702.08508}{\emph{Geometric Manin's conjecture and rational curves}}, Compos. Math. \textbf{155} (2019), 833--862.

\bibitem[Ma36]{Ma}
K.~Mahler, \href{https://doi.org/10.1112/jlms/s1-11.2.136}{\emph{Note on Hypothesis~$K$ of Hardy and Littlewood}}, J.~London Math. Soc. \textbf{11} (1936), 136--138.

\bibitem[McK11]{McK}
D.~McKinnon, \href{https://arxiv.org/abs/1011.5825}{\emph{Vojta's conjecture implies the Batyrev--Manin conjecture for $K3$ surfaces}}, Bull. Lond. Math. Soc. \textbf{43} (2011), 1111--1118.

\bibitem[OAI26]{OAI}
OpenAI, \href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/preprints/Vojtas-conjecture-and-strong-Bombieri-Lang-December-11-2026/paper.pdf}{\emph{Vojta's conjecture and strong Bombieri--Lang}}, preprint, 11 December 2026.

\bibitem[PS14]{PS}
M.~Popa and C.~Schnell, \href{https://doi.org/10.2140/ant.2014.8.2273}{\emph{On direct images of pluricanonical bundles}}, Algebra Number Theory \textbf{8} (2014), 2273--2295.

\bibitem[Se92]{Se}
J.-P.~Serre, \emph{Lie algebras and Lie groups}, 2nd edn, Lecture Notes in Mathematics \textbf{1500}, Springer, Berlin, 1992.

\bibitem[Sil87]{Sil87}
J.~H.~Silverman, \href{https://doi.org/10.1007/BF01461718}{\emph{Arithmetic distance functions and height functions in Diophantine geometry}}, Math. Ann. \textbf{279} (1987), 193--216.

\bibitem[Ta20]{Tan}
S.~Tanimoto, \href{https://doi.org/10.2140/ant.2020.14.731}{\emph{On upper bounds of Manin type}}, Algebra Number Theory \textbf{14} (2020), 731--761.

\bibitem[Vo11]{Voj}
P.~Vojta, \href{https://math.berkeley.edu/~vojta/cime/cime.pdf}{\emph{Diophantine approximation and Nevanlinna theory}}, in \emph{Arithmetic geometry}, Lecture Notes in Mathematics \textbf{2009}, Springer, Berlin, 2011, 111--224.

\bibitem[Wa12]{Walsh}
M.~N.~Walsh, \href{https://arxiv.org/abs/1105.1551}{\emph{The inverse sieve problem in high dimensions}}, Duke Math.~J. \textbf{161} (2012), 2001--2022.

\bibitem[Zh06]{Zh06}
Q.~Zhang, \href{https://arxiv.org/abs/math/0408301}{\emph{Rational connectedness of log $\Q$-Fano varieties}}, J.~Reine Angew. Math. \textbf{590} (2006), \mbox{131--142}.

\end{thebibliography}
\end{document}